\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathcal F}
\newcommand{\m}{\mathfrak m}
\newcommand{\n}{\mathfrak n}
\newcommand{\w}[1]{[\mathtt{#1}]}
\newcommand{\chE}{\operatorname{ch}_{E}}
\newcommand{\chJM}{\operatorname{ch}_{\mathrm{JM}}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\topm}{\operatorname{top}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\HOM}{\operatorname{HOM}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\qdim}{\operatorname{qdim}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\wt}{\operatorname{wt}}

\numberwithin{equation}{section}
\hypersetup{pdftitle={A counterexample to a question of Geiss, Leclerc and Schroer},pdfauthor={},pdfsubject={Dual canonical bases and nilpotent preprojective modules}}
\title[A counterexample to a question of GLS]{A counterexample to a question of Geiss, Leclerc and Schr\"oer}
\date{November 24, 2026}

\begin{document}
\begin{abstract}
We construct a dual canonical basis element of weight
$4\alpha_0+4\alpha_1$ in affine type $A_1^{(1)}$ which is not the
evaluation function of any finite-dimensional nilpotent preprojective
module. We prove that every dual canonical basis element in Dynkin
types $A_5$ and $D_4$ is the evaluation function of a finite-dimensional
preprojective module, with all bases specialized at $q=1$ over $\C$.
\end{abstract}
\maketitle

\section{Introduction}

Lusztig introduced canonical bases for quantized enveloping algebras in
finite simply laced type \cite{Lus90} and constructed them for symmetric Cartan data
using varieties of quiver representations and perverse sheaves
\cite{Lus91}. Kashiwara constructed crystal bases and global crystal
bases for symmetrizable Kac--Moody algebras by algebraic methods
\cite{Kas91}. The specialization of the canonical basis at $q=1$
gives a basis of the corresponding ordinary enveloping algebra. A second geometric
construction uses constructible functions on varieties of nilpotent
preprojective modules. Lusztig extended this construction from finite
and affine types to arbitrary symmetric Cartan data in \cite{Lus00}.
The resulting semicanonical basis is indexed by the irreducible
components of these varieties. Canonical basis elements are represented
by simple perverse sheaves arising from flag maps, whereas semicanonical
elements are normalized by their generic values on irreducible
components.

We work over $\C$. Let $Q$ be a finite quiver without oriented cycles,
with vertex set $I$ and arrow set $Q_1$.
Its double $\overline Q$ contains, for each arrow $a:i\to j$,
a reverse arrow $a^*:j\to i$. The preprojective algebra is
\[
 \Pi(Q)=\C\overline Q\Big/
 \Big\langle\sum_{a\in Q_1}(aa^*-a^*a)\Big\rangle,
\]
where $\C\overline Q$ is the path algebra. For a finite-dimensional
module $M$, write $M_i$ for its vertex spaces. The module is nilpotent
if all sufficiently long paths act by zero. Its dimension vector is
$\underline{\dim}M=(\dim_\C M_i)_{i\in I}$, identified with the weight
$\sum_i(\dim_\C M_i)\alpha_i$, where $\alpha_i$ are the simple roots.
Write $S_i$ for the one-dimensional simple module at vertex $i$.
The underlying graph defines a symmetric generalized Cartan matrix:
its diagonal entries are $2$, and its $ij$ entry for $i\ne j$ is minus
the number of edges joining $i$ and $j$. Let $\n$ be the positive part
of the associated Kac--Moody algebra, with Chevalley generators $E_i$.
Its enveloping algebra has graded dual
\[
 U(\n)^*_{\mathrm{gr}}
 =\bigoplus_{\nu}U(\n)_\nu^*,
 \qquad \nu=\sum_{i\in I}\nu_i\alpha_i,\quad
 \nu_i\in\Z_{\geq0}.
\]
Lusztig's convolution algebra generated by the indicator functions of
the $S_i$ is isomorphic to $U(\n)$, with $E_i$ corresponding to the
indicator of $S_i$. For a nilpotent module $M$, view
$u\in U(\n)_\nu$ as a constructible function and set
$\delta_M(u)=u(M)$ when $\nu=\underline{\dim}M$ and
$\delta_M(u)=0$ otherwise. This defines
$\delta_M\in U(\n)^*_{\mathrm{gr}}$ of weight
$\underline{\dim}M$ \cite[\S2.2]{GLS11}. Throughout, the dual canonical
basis means the specialization at $q=1$ of the integral dual canonical
basis of the quantum half.

Kashiwara and Saito constructed the geometric crystal on the
irreducible components and related its labels to those of the canonical
basis \cite{KS97}. They also exhibited reducible singular support in
type $A$, answering a question arising from the perverse-sheaf
construction. Subsequent comparisons revealed differences in the
bases themselves. Leclerc's imaginary vectors have squares which are
not powers of $q$ times a single dual canonical vector; his examples
disproved the Berenstein--Zelevinsky multiplication conjecture
\cite{Lec03}. Geiss, Leclerc and Schr\"oer proved that, among simple
simply laced Dynkin types, the canonical and semicanonical bases coincide
exactly in type $A_n$ with $n\leq4$ \cite[Theorem~1.2]{GLS05}.
The dual semicanonical basis consists of generic evaluation
functionals: on a dense open subset of each irreducible component,
$\delta_M$ is constant. The same authors related products of these
vectors to generic direct-sum decompositions of modules, linking
multiplication to the geometry of irreducible components
\cite[Theorem~1.1]{GLS05}.

Geiss, Leclerc and Schr\"oer asked whether every dual canonical basis
element is $\delta_M$ for some finite-dimensional nilpotent
preprojective module $M$ \cite[2008 author's version, \S23.2]{GLS07},
\cite[\S18.4]{GLS11}. Their setting allows every symmetric generalized
Cartan matrix, including multiple edges. The adjacent Open Orbit
Conjecture concerns equality of the dual canonical and dual
semicanonical vectors with the same crystal label for a component containing an open orbit
\cite[\S18.3]{GLS11}. The evaluation question ranges over all points
of all nilpotent module varieties. Its authors already gave a
Kronecker example of dimension $(2,2)$: the two forward arrows are
$I_2$ and a Jordan block $J_2(\lambda)$, while the reverse arrows are
zero. Here $I_2$ is the identity matrix and $\lambda\in\C$. The
evaluation is a dual canonical element, whereas the generic evaluation
on its component is a different vector. A composition-flag variety has
Euler characteristic $1$ for this module and $2$ for a generic direct
sum of two regular simple modules \cite[\S18.4]{GLS11}. Special points
are therefore essential to the realization problem.

Explicit flag calculations in the same affine type were developed by
Scott \cite{Sco07}. For shape modules, he expressed composition-flag
Euler characteristics as counts of chess tableaux and obtained
block-Toeplitz determinant formulas for their evaluation functions.
These results provide families for which evaluation can be computed
directly from combinatorial data. Our counterexample is also specified
by its complete composition-flag character; its nonrealizability is
proved by classifying every module compatible with the support of that
character.

We fix the conventions for this comparison. For a word
$\mathbf i=i_1\cdots i_d$ in $I$, let $[\mathbf i]$ denote its formal
word symbol and $\alpha_{i_1}+\cdots+\alpha_{i_d}$ its weight.
If $M$ has total dimension $d=\sum_i\dim_\C M_i$, let
$\F_{\mathbf i}(M)$ be the projective variety of submodule flags
\[
 0=M^0\subset M^1\subset\cdots\subset M^d=M,
 \qquad M^r/M^{r-1}\simeq S_{i_r}.
\]
Words thus record ascending flags, from socle to head. For a homogeneous
functional $f$ and a module $M$ of the same weight, define
\begin{equation}\label{eq:eulerchar}
 \begin{aligned}
 \chE(f)&=\sum_{\mathbf i}f(E_{i_1}\cdots E_{i_d})[\mathbf i],\\
 \chE(M)&=\sum_{\mathbf i}\chi\bigl(\F_{\mathbf i}(M)\bigr)[\mathbf i],
 \end{aligned}
\end{equation}
where the sums run over words of that weight and $\chi$ is the
topological Euler characteristic, equivalently the compactly supported
Euler characteristic for these projective varieties. We use the
convolution convention in which the first factor is evaluated on the
submodule and the second on the quotient \cite[\S2.2]{GLS11}. Hence
\begin{equation}\label{eq:GLSpairing}
 \delta_M(E_{i_1}\cdots E_{i_d})
 =\chi\bigl(\F_{\mathbf i}(M)\bigr),
 \qquad \chE(\delta_M)=\chE(M).
\end{equation}
Ordinary Chevalley monomials span each weight space, so these characters
determine the corresponding functionals.

For the counterexample, take $Q$ to be the Kronecker quiver with two
arrows from $0$ to $1$, and put $\Pi=\Pi(Q)$. Its Cartan matrix and
minimal positive imaginary root are
\[
 \begin{pmatrix}2&-2\\-2&2\end{pmatrix},\qquad
 \delta=\alpha_0+\alpha_1.
\]
Set
\begin{equation}\label{eq:target}
 \begin{split}
 a&=\w{01010101},\\
 P&=4\bigl(\w{01101001}+\w{01100101}+\w{01011001}\bigr),
 \qquad C=P+2a.
 \end{split}
\end{equation}

\begin{theorem}\label{thm:main}
There is a specialized dual canonical basis element
$b^*\in U(\n)^*_{4\delta}$ whose ordinary word character is $C$.
For every finite-dimensional nilpotent $\Pi$-module $M$, one has
$\delta_M\ne b^*$.
\end{theorem}

Sections~\ref{sec:hecke}--\ref{sec:canonical} construct this element from
a simple Hecke module and determine its complete character.
Sections~\ref{sec:reduction}--\ref{sec:flags} reduce a possible module
realization to a local Gorenstein algebra of length eight, classify the
resulting algebras, including nonhomogeneous relations, and compute
their flag characters.

The two representation-infinite tame Dynkin preprojective algebras have
a different outcome. The work of Geiss and Schr\"oer on tubular module
varieties \cite{GS03} describes the generic decompositions for type
$A_5$ and their analogue in type $D_4$. Geiss, Leclerc and Schr\"oer
used this description for a detailed semicanonical-basis analysis in
type $A_5$ \cite[Sections~14--17 and~19.1]{GLS05}. The tubular
models have weights $(2,3,6)$ and $(3,3,3)$, respectively. The cluster
categories of tame canonical algebras have connected cluster-tilting
graphs, as proved by Barot, Kussin and Lenzing \cite{BKL10}.
Barot and Geiss constructed categorifications of tubular cluster
algebras and described their cluster variables using real Schur roots
\cite{BG12}.
In these two Dynkin types, Baumann also computed canonical expansions
and semicanonical pairings for explicit two-parameter crystal families
in his study of the quantum Frobenius morphism \cite[\S5]{Bau12}.

The rank-two canonical calculation used here comes from Lampe's
description of a Kronecker quantum unipotent cell
\cite{Lampe2011}. His distinguished family of dual canonical vectors
specializes to a recurrence of Chebyshev polynomials of the second kind
\cite[Corollary~4.4 and \S5.1]{Lampe2011}. We use this recurrence with
its projective coefficient to construct evaluation functions of
indecomposables in ordinary tubes. Qin identifies dual canonical bases
with common triangular bases for quantum unipotent cells after
localization and rescaling \cite{QinCanonical}. His freezing and
coefficient-change results provide tools for transporting these bases
\cite{QinAnalogs}. We apply them to the tubular construction at every
slope and compare the resulting vectors with the entire dual
semicanonical basis.

For a Dynkin diagram, let $N$ denote a maximal unipotent subgroup of the
simply connected complex algebraic group with that diagram, and set
$\n=\operatorname{Lie}N$. Its coordinate ring is
$\C[N]=U(\n)^*_{\mathrm{gr}}$.

\begin{theorem}\label{thm:tame-summary}
Let $\Lambda=\Pi(A_5)$ or $\Pi(D_4)$, and let $\mathbf B^*_\Lambda$
be the specialized dual canonical basis of $\C[N]$.
For every $b\in\mathbf B^*_\Lambda$ there is a finite-dimensional
$\Lambda$-module $M$ such that $b=\delta_M$.
\end{theorem}

Theorem~\ref{thm:tame-realization} gives an explicit construction.
A generic module in an irreducible component consists of a rigid
summand and, when present, distinct ordinary mouths at one slope.
We retain the rigid summand and replace these mouths by one
indecomposable of the same total length in an ordinary tube.
Sections~\ref{sec:tame}--\ref{sec:tame-exhaustion}
compute its character, prove canonical-basis membership with all
projective coefficients, and use a unitriangular comparison to obtain
every dual canonical basis element.

\section{A simple Hecke module with complete character \texorpdfstring{$C$}{C}}\label{sec:hecke}

\subsection{Rank-one generators and the primitive exterior square}

Let $H_8(h)$ be the finite Hecke algebra with generators $T_1,\ldots,T_7$.
Fix $h=-1$, so that its relations are
\[
 (T_i+1)^2=0,\qquad
 T_iT_{i+1}T_i=T_{i+1}T_iT_{i+1},\qquad
 T_iT_j=T_jT_i\quad(|i-j|>1).
\]
On $K=\C^7$ with basis $e_1,\ldots,e_7$, let $\delta_{ij}$ be $1$
if $i=j$ and $0$ otherwise, and set
\begin{equation}\label{eq:chainform}
 \Omega(e_i,e_j)=\delta_{j,i+1}-\delta_{j,i-1},\qquad
 N_i(z)=\Omega(e_i,z)e_i,\qquad T_i=-1+N_i.
\end{equation}
The radical of $\Omega$ is the line
$\C(e_1+e_3+e_5+e_7)$. It is killed by every $N_i$.
Consequently $\Omega$ descends to a nondegenerate alternating form on
\[
 W=K/\rad\Omega,
 \qquad \dim W=6.
\]
Write $v_i$ for the image of $e_i$. The same notation $N_i,T_i$ denotes
the induced endomorphisms of $W$.

One has $N_i^2=0$; for
adjacent $A=N_i$, $B=N_{i+1}$, one has $ABA=-A$ and $BAB=-B$.
Thus
\[
 (-1+A)(-1+B)(-1+A)=-1+A+B-AB-BA,
\]
which is symmetric in $A,B$. Distant $N_i,N_j$ have both products zero.
This proves the relations on $W$.

Each $g_i=-T_i=1-N_i$ preserves $\Omega$. Let $c:\Lambda^2W\to\C$
be contraction, $c(u\wedge v)=\Omega(u,v)$, and let
$\beta=\sum_{k=1}^3p_k\wedge q_k$ for a symplectic basis with
$\Omega(p_k,q_l)=\delta_{kl}$. Then $\beta$ is invariant and
$c(\beta)=3$, giving
\begin{equation}\label{eq:primitive}
 \Lambda^2W=\C\beta\oplus\ker c,
 \qquad L=\Lambda^2W/\C\beta\simeq\ker c,
 \qquad \dim L=14.
\end{equation}
The Hecke generators on the exterior square and its quotient are
\begin{equation}\label{eq:exteriorgenerators}
 \mathsf T_i=-\Lambda^2T_i=-\Lambda^2g_i.
\end{equation}
Since $N_i$ has rank one,
$\Lambda^2(1-N_i)=1-D_i$, where
$D_i(u\wedge v)=N_iu\wedge v+u\wedge N_iv$ and $D_i^2=0$.
Hence $(\mathsf T_i+1)^2=0$. The braid and distant commutation relations follow
from functoriality of the exterior power, with the same scalar on both
sides. Both the invariant line and the quotient are therefore Hecke modules.

\begin{lemma}\label{lem:simple}
The $H_8(-1)$-module $L$ is simple over $\C$.
\end{lemma}
\begin{proof}
Let $\Sp(W)$ be the group of linear automorphisms preserving $\Omega$,
and let $G$ be the Zariski closure of the group generated by the $g_i$
in $\Sp(W)$. For every integer $m$, $g_i^m=1-mN_i$, so $G$ contains
$1-tN_i$ for all $t\in\C$. Its Lie algebra therefore contains all $N_i$.
For $u,v\in W$, write
\[
 Q_{u,v}(z)=\Omega(v,z)u+\Omega(u,z)v.
\]
Writing $\mathfrak{sp}(W)$ for the Lie algebra of $\Sp(W)$,
the identification $\operatorname{Sym}^2W\simeq\mathfrak{sp}(W)$ sends
the symmetric tensors to these operators. Direct calculation gives
\[
 [N_i,N_{i+1}]=Q_{v_i,v_{i+1}},\qquad
 [Q_{v_i,v_{j-1}},N_j]=Q_{v_i,v_j}\quad(j\ge i+2).
\]
Together with $Q_{v_i,v_i}=2N_i$, this gives every $Q_{v_i,v_j}$ for
$1\le i\le j\le6$. The vectors $v_1,\ldots,v_6$ form a basis, so these
operators span $\mathfrak{sp}(W)$. Thus $G$ is a closed subgroup of $\Sp(W)$ whose Lie algebra is
$\mathfrak{sp}(W)$. Over $\C$ a closed algebraic subgroup has the
dimension of its Lie algebra. It follows that the identity component
of $G$ has the same dimension as $\Sp(W)$, and hence is all of the
connected group $\Sp(W)$. Therefore $G=\Sp(W)$.

For the diagonal symplectic torus, let $\varepsilon_i$ be the weight
of $p_i$, so that $q_i$ has weight $-\varepsilon_i$.
The twelve nonzero weights of $\ker c$ are
$\pm\varepsilon_i\pm\varepsilon_j$ ($i<j$), each with multiplicity one.
Its zero-weight space is
\[
 \left\{\sum_{k=1}^3a_kp_k\wedge q_k:\ \sum_{k=1}^3a_k=0\right\}.
\]
A nonzero invariant subspace is a direct sum of its torus weight spaces.
If it contains only zero-weight vectors, take a nonzero such vector and
choose $i,j$ with $a_i\ne a_j$. The symplectic root operator
$p_j\mapsto p_i$, $q_i\mapsto-q_j$ sends it to
$(a_j-a_i)p_i\wedge q_j\ne0$.
Thus the subspace contains a nonzero weight vector. The symplectic Weyl
group is transitive on the twelve nonzero weights, so it contains all their
weight spaces. The opposite root operator sends $p_i\wedge q_j$ to
$p_j\wedge q_j-p_i\wedge q_i$; these differences span the remaining
two-dimensional zero-weight space. The subspace is all of $\ker c$.

An $\mathsf T_i$-invariant subspace is invariant under $\Lambda^2g_i=-\mathsf T_i$ and
their inverses, hence under their Zariski closure. The preceding
irreducibility proves the assertion for $L$.
\end{proof}

\subsection{Jucys--Murphy operators}

The normalized Jucys--Murphy elements of $H_8(-1)$ are
\begin{equation}\label{eq:JMrecursion}
 J_1=1,\qquad J_{r+1}=-T_rJ_rT_r.
\end{equation}
For a finite-dimensional $H_8(-1)$-module $V$ and
$\mathbf i=i_1\cdots i_8\in\{0,1\}^8$, put
\[
 \begin{aligned}
 V_{\mathbf i}&=\bigcap_{r=1}^8
 \ker\bigl((J_r-(-1)^{i_r})^{\dim V}\bigr),\\
 \chJM(V)&=\sum_{\mathbf i}\dim V_{\mathbf i}[\mathbf i].
 \end{aligned}
\]
Thus residues $0,1$ correspond to generalized eigenvalues $+1,-1$.
For the module $W$, set
\[
 a_0=a_4=0,\qquad a_k=v_1+v_3+\cdots+v_{2k-1},\qquad
 b_k=v_{2k},\qquad W_k=\langle a_k,b_k\rangle\quad(1\le k\le3).
\]
These vectors satisfy $\Omega(a_k,b_l)=\delta_{kl}$ and
$\Omega(a_k,a_l)=\Omega(b_k,b_l)=0$, so $W=W_1\oplus W_2\oplus W_3$
is an orthogonal sum of symplectic planes. In particular
$\beta=\sum_k a_k\wedge b_k$.
The complete generator action in this basis is
\begin{equation}\label{eq:smallN}
 \begin{aligned}
 N_{2k}a_l&=-\delta_{kl}b_k,&N_{2k}b_l&=0 &&(1\le k\le3),\\
 N_{2k-1}a_l&=0,&N_{2k-1}b_l&=
 (\delta_{kl}-\delta_{k-1,l})(a_k-a_{k-1}) &&(1\le k\le4).
 \end{aligned}
\end{equation}
In \eqref{eq:smallN}, $1\le l\le3$.
In the ordered basis $(a_k,b_k)$, the recursion gives
\begin{equation}\label{eq:JMtable}
 J_r|_{W_k}=
 \begin{cases}
  (-1)^{r-1}I_2,&r<2k,\\[2pt]
  \begin{pmatrix}-1&2\\0&-1\end{pmatrix},&r=2k,\\[7pt]
  \begin{pmatrix}-1&-2\\0&-1\end{pmatrix},&r=2k+1,\\[7pt]
  (-1)^rI_2,&r>2k+1.
 \end{cases}
\end{equation}
At an internal odd step $r=2k-1$, put $J=J_{2k-1}$ and $N=N_{2k-1}$, and set
$(A,B)=(a_{k-1},b_{k-1})$ and $(a,b)=(a_k,b_k)$. Before that step,
\[
 \begin{gathered}
 JA=-A,\quad JB=-B-2A,\quad Ja=a,\quad Jb=b,\\
 NB=A-a,\quad Nb=a-A,\quad NA=Na=0.
 \end{gathered}
\]
Substitution into $-(1-N)J(1-N)$ gives
$A\mapsto A$, $B\mapsto B$, $a\mapsto-a$, $b\mapsto-b+2a$.
At an even step, the only nontrivial check is
\[
 -\begin{pmatrix}1&0\\1&1\end{pmatrix}
  \begin{pmatrix}-1&2\\0&-1\end{pmatrix}
  \begin{pmatrix}1&0\\1&1\end{pmatrix}
 =\begin{pmatrix}-1&-2\\0&-1\end{pmatrix}.
\]
The endpoint actions $N_1b_1=a_1$ and $N_7b_3=a_3$ give $J_2$ and
$J_8=I$. This proves \eqref{eq:JMtable} by induction, including the
absence of off-diagonal blocks. The three full words on $W_1,W_2,W_3$ are
\begin{equation}\label{eq:Wwords}
 w_1=\mathtt{01101010},\qquad
 w_2=\mathtt{01011010},\qquad
 w_3=\mathtt{01010110},
\end{equation}
each with multiplicity two.

Let $J_r^{\mathrm{ext}}$ denote the normalized JM operators for the
generators $\mathsf T_i$ of \eqref{eq:exteriorgenerators}. Their recursion gives
\begin{equation}\label{eq:extJM}
 J_r^{\mathrm{ext}}=(-1)^{r-1}\Lambda^2J_r.
\end{equation}
Equation \eqref{eq:extJM} follows inductively from
$\mathsf T_r=-\Lambda^2T_r$:
\[
 -\mathsf T_r\bigl((-1)^{r-1}\Lambda^2J_r\bigr)\mathsf T_r
 =(-1)^r\Lambda^2(T_rJ_rT_r)
 =(-1)^r\Lambda^2J_{r+1}.
\]
The final equality uses that $\Lambda^2(-A)=\Lambda^2A$.
Every block in \eqref{eq:JMtable} has determinant one. Thus each
$\Lambda^2W_k$ has word $a$. On $W_i\wedge W_j\simeq W_i\otimes W_j$,
the word is the bitwise sum modulo two of the alternating word and
$w_i,w_j$. This gives the entire character:
\begin{center}
\begin{tabular}{@{}lcl@{}}
\toprule
JM-stable exterior summand&Dimension&Word\\
\midrule
$\bigoplus_{k=1}^3\Lambda^2W_k$&3&$\mathtt{01010101}$\\
$W_1\wedge W_2$&4&$\mathtt{01100101}$\\
$W_1\wedge W_3$&4&$\mathtt{01101001}$\\
$W_2\wedge W_3$&4&$\mathtt{01011001}$\\
\bottomrule
\end{tabular}
\end{center}
Each summand has a single simultaneous generalized eigenvalue; its entire
dimension counts, even when a JM operator has a nontrivial Jordan block.
The invariant line $\C\beta$ has $\mathsf T_i=-1$, hence word $a$. Passing to the
simple quotient removes one copy of $a$. We have proved
\begin{equation}\label{eq:heckechar}
 \chJM(\Lambda^2W)=P+3a,\qquad \chJM(L)=P+2a=C.
\end{equation}
In particular, all other word coefficients are zero.

\section{Identification with a dual canonical basis element}\label{sec:canonical}

Let $\alpha=4\alpha_0+4\alpha_1$, and let $R_\alpha$ be the
Khovanov--Lauda--Rouquier (quiver Hecke) algebra for the Cartan
matrix in Section~1, with the
parameters of Brundan--Kleshchev \cite[Section~2.3]{BK09}.
Its word idempotents are denoted by $e(\mathbf i)$.
Let $\Lambda_0$ be the fundamental weight at vertex $0$.
The Hecke/KLR isomorphism
\cite[Main Theorem and \S4.1]{BK08}, equivalently
\cite[Theorem 4.1]{BK09}, identifies the charge-zero level-one
cyclotomic quotient $R_\alpha^{\Lambda_0}$ with the relevant block of
$H_8(-1)$ and preserves every word idempotent $e(\mathbf i)$.
For the commuting affine-Hecke generators $X_r$, the convention is
$T_rX_rT_r=hX_{r+1}$ with $X_1=1$; at $h=-1$ it is precisely
\eqref{eq:JMrecursion}. Thus $e(\mathbf i)L$ is the simultaneous
generalized eigenspace computed above.

The algebra has a graded anti-involution $*$ fixing its word
idempotents, polynomial generators and crossing generators
\cite[Section~2.7]{BK09}. The graded dual $V^{\circledast}$ of a
finite-dimensional graded module $V$ has degree-$m$ part
$\Hom_\C(V_{-m},\C)$ and action $(af)(v)=f(a^*v)$.
Such a module is self-dual if $V\simeq V^{\circledast}$.
By \cite[Theorem 4.11]{BK09}, $L$ has a self-dual graded lift.
Inflate it along $R_\alpha\twoheadrightarrow R_\alpha^{\Lambda_0}$.
The submodules are unchanged by this surjection, so the inflated module
remains simple; its word spaces and self-duality are unchanged as well.
The order of the Hecke parameter $-1$ is two, giving the affine
$A_1^{(1)}$ Cartan matrix used here.

Put $\A=\Z[q,q^{-1}]$. Let \({}_\A\mathbf f\) be the divided-power
integral form of the quantum half for this Cartan matrix, with
generators $\theta_0,\theta_1$. For each positive-root-lattice weight
$\nu$, let $\operatorname{Proj}R_\nu$ denote the category of finitely
generated graded projective $R_\nu$-modules. The categorification
isomorphism is
\[
 \gamma:{}_\A\mathbf f\longrightarrow
 \bigoplus_\nu K_0(\operatorname{Proj}R_\nu).
\]
Here $K_0$ is the split Grothendieck group and the grading shift gives
its $\A$-module structure. Multiplication corresponds to induction,
so \cite[Theorem 2.7]{BK09} gives, in the stated order,
\begin{equation}\label{eq:wordprojective}
 \gamma(\theta_{i_1}\cdots\theta_{i_8})=[R_\alpha e(\mathbf i)].
\end{equation}
For graded modules $P,V$, let $\HOM(P,V)$ be the graded vector space
whose degree-$m$ part consists of module maps sending $P_k$ to
$V_{k+m}$ for every $k$. For a finite-dimensional graded vector space
$V$, put $\qdim V=\sum_m q^m\dim V_m$.
For a finitely generated graded projective $P$, its projective dual is
$P^\#=\HOM_{R_\alpha}(P,R_\alpha)$ with action
$(af)(p)=f(p)a^*$. Corollary~2.6 of \cite{BK09} shows that the
projective cover of a self-dual simple module is self-dual under $\#$.
Over $\C$, Theorem~5.19 of \cite{BK09} identifies these self-dual
indecomposable projectives with the canonical basis under $\gamma$.
The graded Cartan pairing is
$\langle[P],[L]\rangle=\qdim\HOM_{R_\alpha}(P,L)$.
If $P_b$ is the self-dual projective corresponding to a canonical vector
$b$, this pairing is $1$ when its head is $L$ and $0$ otherwise. Hence
$[L]$ gives the functional dual to a canonical basis vector.
Moreover evaluation at the idempotent gives a graded isomorphism
\[
 \HOM_{R_\alpha}(R_\alpha e(\mathbf i),L)\simeq e(\mathbf i)L.
\]
After specializing the grading variable $q$ to $1$ and identifying
$\theta_i$ with $E_i$, the corresponding dual canonical functional is
therefore characterized by
\begin{equation}\label{eq:canonicalpairing}
 \boxed{\ b^*(E_{i_1}\cdots E_{i_8})=\dim_\C e(\mathbf i)L.\ }
\end{equation}
The pairing takes values in $\A$. Its semilinearity in the first
argument specializes to ordinary bilinearity at $q=1$.
Both \eqref{eq:GLSpairing} and \eqref{eq:canonicalpairing} evaluate
the same ordered ordinary Chevalley monomial. Complete-flag Euler
characteristics include the factorial contributed by refinements of
an isotypic semisimple block. The specialization changes the grading
parameter $q$, while the Hecke parameter remains $h=-1$.
The character formula \cite[(2.28)]{BK09} and
\eqref{eq:heckechar} now prove the existence assertion in
Theorem~\ref{thm:main}, with exactly the coefficients in $C$.

\section{Consequences of the word support}\label{sec:reduction}

\subsection{Socle multiplicities and word support}

\begin{lemma}\label{lem:soclerun}
Let $M$ be a finite-dimensional nilpotent module over a quiver algebra
without vertex loops. For a vertex $i$, let
$s_i=\dim\Hom(S_i,M)$. The largest integer $r\ge0$ for which some word
beginning with $i^r$ has nonzero flag Euler characteristic is exactly $s_i$.
Every nonzero nilpotent module has a nonzero word coefficient.
\end{lemma}
\begin{proof}
A submodule supported only at $i$ is semisimple, since there are no
loops. A flag beginning with $i^r$ therefore requires $r\le s_i$.
For the reverse inequality, let $\soc_iM$ be the sum of all simple
submodules isomorphic to $S_i$, and put $S=\soc_iM\simeq S_i^{s_i}$.
It is the unique submodule supported at $i$ of that dimension.
Write $\operatorname{Flag}(S)$ for the complete flag variety of the
vector space $S$. For every suffix $v$ there is an isomorphism of varieties
\begin{equation}\label{eq:socleproduct}
 \F_{i^{s_i}v}(M)\simeq
 \operatorname{Flag}(S)\times\F_v(M/S),
 \qquad
 \chi\F_{i^{s_i}v}(M)=s_i!\,\chi\F_v(M/S).
\end{equation}
Every nonzero nilpotent module has nonzero socle: a nonzero last term
of its radical filtration is annihilated by all arrows. Induction on
dimension, repeatedly removing a nonzero entire isotypic socle and using
\eqref{eq:socleproduct}, therefore produces a word with Euler
characteristic a positive product of factorials. For the zero module,
the empty word has coefficient one. Apply this assertion to $M/S$ to
obtain a suffix with nonzero coefficient, proving the reverse inequality.
\end{proof}

\subsection{Ordinary commuting odd operators and the cyclic dual}

Write the two arrows as $\mathsf a_1,\mathsf a_2:0\to1$ and their
reverses as $\mathsf a_1^*,\mathsf a_2^*:1\to0$, with relations
\[
 \mathsf a_1^*\mathsf a_1+\mathsf a_2^*\mathsf a_2=0,\qquad
 \mathsf a_1\mathsf a_1^*+\mathsf a_2\mathsf a_2^*=0.
\]
On the parity-graded vector space $M_0\oplus M_1$ define
\begin{equation}\label{eq:xy}
 x|_{M_0}=\mathsf a_1,\quad x|_{M_1}=\mathsf a_2^*,\qquad
 y|_{M_0}=\mathsf a_2,\quad y|_{M_1}=-\mathsf a_1^*.
\end{equation}
The two relations are exactly $xy=yx$. Conversely these formulas recover
all four arrows from any pair of commuting odd operators. A graded
subspace is a submodule exactly when it is $x,y$-stable. Nilpotence of
all sufficiently long paths is equivalent to $(x,y)^NM=0$ for some $N$:
restricting a word in $x,y$ to a fixed source parity gives the corresponding
arrow path, up to sign, and every arrow path arises in this way.
An odd operator interchanges $M_0$ and $M_1$.
Let $(M^\vee)_i=\Hom_\C(M_i,\C)$, with the ordinary transpose actions
\[
 (xf)(m)=f(xm),\qquad (yf)(m)=f(ym).
\]
These actions commute, so they define another module of the same kind.
For $\rev(i_1\cdots i_d)=i_d\cdots i_1$, annihilators give
\begin{equation}\label{eq:dualflags}
 \F_{\mathbf i}(M^\vee)\simeq\F_{\rev(\mathbf i)}(M).
\end{equation}
Here $\soc M=\ker x\cap\ker y$ and $\topm M=M/(xM+yM)$.
Suppose now that $\chE(M)=C$. Its support has no word beginning in $1$
or $00$. Lemma~\ref{lem:soclerun} gives $\soc M=S_0$.
Its support has no word ending in $0$ or $11$; the same lemma and
\eqref{eq:dualflags} give $\topm M=S_1$.
Thus $M^\vee$ has an even one-dimensional head and an odd
one-dimensional socle. Choose an even lift $v$ of a head generator.
Writing $\mathfrak r=(x,y)$, one has $M^\vee=\C v+\mathfrak rM^\vee$.
Iteration and $\mathfrak r^NM^\vee=0$ give $M^\vee=\C[x,y]v$.
The surjective map $\C[[x,y]]\to M^\vee$, $f\mapsto f(x,y)v$, has
a parity-stable ideal kernel $I$ containing $\mathfrak r^N$. It gives
\begin{equation}\label{eq:cyclic}
 M^\vee\simeq A:=\C[[x,y]]/I.
\end{equation}
The algebra $A$ is Artinian local of length eight, with maximal ideal
$\mathfrak m=(x,y)/I$. Its cotangent space
$\mathfrak m/\mathfrak m^2$ is purely odd and has dimension at most two.
Its one-dimensional socle is the Artinian Gorenstein condition.

\section{Length-eight algebras with odd socle}\label{sec:classification}

\begin{proposition}\label{prop:classification}
Let $A$ be a commutative local $\C$-algebra of length eight, with a
$\Z/2$-grading, even residue field, purely odd cotangent space of dimension
at most two, and one-dimensional odd socle. As a graded algebra it is
isomorphic to one of
\begin{equation}\label{eq:threealgebras}
 \begin{aligned}
 T&=\C[t]/(t^8),&&|t|=1,\\
 B&=\C[u,v]/(uv,u^5-v^3),&&|u|=|v|=1,\\
 D&=\C[x,y]/(x^2-y^4,xy^2),&&|x|=|y|=1.
 \end{aligned}
\end{equation}
\end{proposition}

\subsection{The Hilbert function}

Write $\m$ for the maximal ideal,
$h_j=\dim\m^j/\m^{j+1}$, and
$s=\max\{j:\m^j\ne0\}$.
Every associated-graded piece is purely of parity $j\bmod2$, since
products of $j$ odd cotangent generators span it. Also
$\m^s\subseteq\soc A$, so $h_s=1$ and $s$ is odd.
All $h_j$ for $0\le j\le s$ are positive, by Nakayama.

If $h_1=1$, an odd lift $t$ generates the algebra; its length gives
$A\simeq T$. The case $h_1=0$ has length one and is impossible.
Assume $h_1=2$. Then length eight gives $s\le6$.
The value $s=1$ would put a two-dimensional maximal ideal in the socle.
For $s=3$ the length is at most $1+2+3+1=7$.
Thus $s=5$ and $h_2+h_3+h_4=4$.
If $h_2=1$, the initial ideal contains two independent binary quadratics.
If they have no common linear factor, a linear syzygy between them
would force a common factor; hence their four linear multiples are
independent. They span the cubic forms, giving $h_3=0$.
If they share a linear factor, their span becomes
$\langle x^2,xy\rangle$ after a linear change. In every degree at least
two, only the pure power of $y$ can survive. The length is then at most
$1+2+1+1+1+1=7$. Both cases contradict length eight. Consequently
\begin{equation}\label{eq:HF}
 (h_0,h_1,h_2,h_3,h_4,h_5)=(1,2,2,1,1,1),\qquad \m^6=0.
\end{equation}

Take $R=\C[[x,y]]$, $\mathfrak r=(x,y)$ and $A=R/I$.
Now $\mathfrak r^6\subset I$. The quadratic initial relations form a
line, generated by a binary quadratic $q_2$. The cubic initial relations
have dimension three, two of which are the linear multiples of $q_2$.
Over $\C$ there are two cases for $q_2$, according as its two factors
are distinct or equal. All substitutions below have odd coordinate
functions and invertible linear part. They are invertible formal
coordinate changes preserving parity and $\mathfrak r^6$; on the finite
quotient they and their inverses are polynomial substitutions.

\subsection{Distinct quadratic factors}

Take odd linear coordinates $u,v$ with $q_2=uv$.
By parity, a lift of this relation is
$Q=uv+q_4$ modulo $\mathfrak r^6$, where $q_4$ is a quartic form.
Choose cubic forms $f_3,g_3$ with
$vf_3+ug_3=q_4$; every quartic monomial lies in $(u,v)$, so this is
possible. The odd coordinates $u+f_3,v+g_3$ have product $Q$ modulo
$\mathfrak r^6$. Hence we may assume $uv\in I$.

Modulo $uv$, the extra cubic initial relation is $cu^3+dv^3$.
If both coefficients were nonzero, the homogeneous quotient by
$(uv,cu^3+dv^3)$ would have Hilbert function $(1,2,2,1)$ and length six:
its fourth powers vanish after multiplying the cubic relation by $u,v$.
It maps onto the associated graded algebra of $A$, contradicting
length eight. Interchanging the variables and rescaling, the extra
relation therefore lifts $v^3$. Modulo $uv$ and $\mathfrak r^6$ its
only further odd terms are $\alpha u^5+\beta v^5$.
Multiplication by the even unit $1-\beta v^2$ removes the last term.
We obtain
\begin{equation}\label{eq:splitinclusion}
 J=(uv,v^3+\alpha u^5,\mathfrak r^6)\subset I.
\end{equation}
The quotient $R/J$ has the eight-element basis
$1,u,u^2,u^3,u^4,u^5,v,v^2$ for every $\alpha$:
mixed terms vanish, $v^3=-\alpha u^5$, and all remaining powers reduce
or vanish. Put $f_1=uv$, $f_2=v^3+\alpha u^5$ and $f_3=u^6$.
These generate $J$: mixed degree-six monomials are multiples of
$uv$, while $u^6=f_3$ and $v^6\equiv\alpha^2u^{10}\equiv0$
modulo $(f_1,f_2,f_3)$.
In lexicographic order $v>u$, the three S-polynomials are
\[
 v^2f_1-uf_2=-\alpha f_3,\qquad
 u^5f_1-vf_3=0,\qquad
 u^6f_2-v^3f_3=\alpha u^{11}.
\]
All reduce to zero, the last by $f_3$. Hence these polynomials form
a Gr\"obner basis with leading monomials $uv,v^3,u^6$.
Its eight standard monomials are the vectors displayed above.
Since $R/I$ also has length eight, $J=I$.
If $\alpha=0$, the independent vectors $u^5,v^2$ lie in the socle,
which is impossible. If $\alpha\ne0$, a constant rescaling gives
$(uv,u^5-v^3)$. Its relations already imply $\mathfrak r^6=0$.
This is $B$.

\subsection{A double quadratic factor}

Take $q_2=x^2$, and write a parity-homogeneous lift modulo
$\mathfrak r^6$ as
\[
 Q=x^2+A_4x^4+B_4x^3y+C_4x^2y^2+D_4xy^3+E_4y^4.
\]
Multiplication by the even unit $1-A_4x^2-B_4xy-C_4y^2$ removes
the first three quartic terms modulo $\mathfrak r^6$.
In the new odd coordinate $x'=x+(D_4/2)y^3$, substitution of
$x=x'-(D_4/2)y^3$ gives $Q=(x')^2+E_4y^4$ modulo $\mathfrak r^6$.
Using this new coordinate as $x$, write $Q=x^2+Ey^4\in I$.

Modulo $\langle x^3,x^2y\rangle$, the extra cubic initial relation is
$cxy^2+dy^3$. If $d\ne0$, the homogeneous quotient has
$x^2=0$ and $y^3=-(c/d)xy^2$. Multiplication first by $x$ gives
$xy^3=0$ and then by $y$ gives $y^4=0$.
Its Hilbert function is $(1,2,2,1)$, contradicting length eight.
Thus the extra relation lifts $xy^2$.
Reducing its quintic terms with $Q$ leaves only
$\alpha xy^4+\beta y^5$. Multiplication by $1-\alpha y^2$ removes the
first, giving $F=xy^2+\beta y^5\in I$.

Set $X=x+\beta y^3$, an odd change. Then $F=Xy^2$, while $Q$ becomes
$X^2-2\beta Xy^3+Ey^4$ modulo degree six. Adding $2\beta yF$ gives
\begin{equation}\label{eq:doubleinclusion}
 J=(X^2+Ey^4,Xy^2,(X,y)^6)\subset I.
\end{equation}
The quotient $R/J$ has the eight-element basis
\[
 1,y,y^2,y^3,y^4,y^5,X,Xy.
\]
Indeed, $X^2=-Ey^4$, $Xy^2=0$, and the degree-six truncation reduce
every monomial to this list. The ideal in \eqref{eq:doubleinclusion} is also generated by
$X^2+Ey^4$, $Xy^2$, and $y^6$.
Put $g_1=X^2+Ey^4$, $g_2=Xy^2$ and $g_3=y^6$.
In lexicographic order $X>y$, their S-polynomials are
\[
 y^2g_1-Xg_2=Eg_3,\qquad
 y^6g_1-X^2g_3=Ey^{10},\qquad
 y^4g_2-Xg_3=0.
\]
They reduce to zero, so the three polynomials form a Gr\"obner basis.
The listed vectors are its eight standard monomials and are independent.
Length comparison
again gives $J=I$. For $E=0$, both $Xy$ and $y^5$ lie in the socle,
which is impossible. For $E\ne0$, scaling $X$ gives $D$.
The relations of $D$ imply $y^6=x^2y^2=0$, so the truncation is automatic.

This completes the proof of Proposition~\ref{prop:classification}.
The socle of $T$ is $\C t^7$. In $B$, put $z=u^5=v^3$.
Multiplication by $u$ has kernel $\langle v,v^2,z\rangle$.
Multiplication by $v$ sends $v$ to $v^2$, sends $v^2$ to $z$,
and kills $z$, so the common kernel is $\C z$.
In $D$, multiplication by $y$ has kernel $\langle y^5,xy\rangle$,
and $x(xy)=y^5$, so its socle is $\C y^5$.
These socles are odd. Each displayed basis contains four even and
four odd elements.

\begin{remark}\label{rem:flagpreservation}
In the regular module $R/I$, graded submodules are graded ideals.
A graded algebra isomorphism therefore
induces isomorphisms of every ideal flag variety. Equivalently, a subspace
is stable under the original coordinates if and only if it is stable under
the new coordinates, since both substitutions are polynomial on the
nilpotent algebra. Duality then preserves all the colored flag varieties
under consideration.
\end{remark}

\section{The complete flag characters and the contradiction}\label{sec:flags}

\subsection{Why coordinate flags give the Euler characteristics}

The algebras $B,D$ admit parity-preserving $\C^*$-actions with weights
\[
 B:\ \wt(u)=3,\ \wt(v)=5;\qquad
 D:\ \wt(x)=2,\ \wt(y)=1.
\]
For $B$, put $z=u^5=v^3$. The basis and its distinct weights are
\[
 (1,u,u^2,u^3,u^4,v,v^2,z),\qquad (0,3,6,9,12,5,10,15).
\]
For $D$ the joint weight and color data are
\begin{center}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Vector&$1$&$y$&$y^2$&$y^3$&$y^4$&$y^5$&$x$&$xy$\\
\midrule
Weight&0&1&2&3&4&5&2&3\\
Color&0&1&0&1&0&1&1&0\\
\bottomrule
\end{tabular}
\end{center}
Every joint weight-and-color space is one-dimensional, including in $D$:
its repeated weights occur only between opposite colors.
Thus the torus-fixed \emph{graded} subspaces, and hence its fixed colored
flags, are coordinate subspaces and coordinate flags.

For a fixed word, the ambient variety of graded flags is a product of
ordinary complete flag varieties in the two parity spaces. Its attracting
Schubert cells are affine spaces contracted by the torus to coordinate
flags, since the weights are distinct within each parity. The submodule
flag variety is closed and torus-invariant. Its intersection with a cell
is closed in that cell; when nonempty, it contains the cell's fixed point
and contracts to it. The intersection has Euler characteristic one.
Using the equality of ordinary and compactly supported Euler
characteristics for complex algebraic varieties and additivity over the
cells, the required Euler characteristic equals the number of fixed flags.

In the following calculation, order basis vectors from the unit toward
the socle. Removing them in that order gives a descending ideal flag of
$A$ and, by annihilators, the ascending flag of $A^\vee$.
Thus the colors in this order give $\chE(A^\vee)$.

\subsection{The three flag characters}

The algebra $T$ has the unique ideal chain
$(t^7)\subset(t^6)\subset\cdots\subset(t)\subset T$.
Consequently
\begin{equation}\label{eq:Tchar}
 \chE(T^\vee)=a.
\end{equation}

For $B$, the multiplication order consists of two chains meeting at their
ends:
\[
 1<u<u^2<u^3<u^4<z,\qquad 1<v<v^2<z.
\]
The unit is first and $z$ is last. The internal chains of lengths four
and two have exactly $\binom62=15$ shuffles.

For $D$, the complete nonzero multiplication arrows are
\[
 \begin{array}{ll}
 y:&1\longmapsto y\longmapsto y^2\longmapsto y^3\longmapsto y^4
          \longmapsto y^5,\qquad x\longmapsto xy,\\[2pt]
 x:&1\longmapsto x,\quad y\longmapsto xy,\quad x\longmapsto y^4,
          \quad xy\longmapsto y^5.
 \end{array}
\]
Put $1$ first and $y^5$ last. Start with the same fifteen shuffles of
\[
 y<y^2<y^3<y^4,\qquad x<xy.
\]
The additional arrows impose exactly $x<y^4$ and $y<xy$.
If $(p,q)$ are the two internal positions occupied by $x,xy$, the first
inequality excludes only $(5,6)$ and the second excludes only $(1,2)$.
There are therefore thirteen fixed colored flags.

Both pairs of internal chains have color strings $1010$ and $10$.
Table~\ref{tab:allflags} lists all fifteen shuffles, grouped by their
complete word, with initial $0$ and final $1$ included. It also lists all
thirteen flags for $D$ by deleting the indicated two positions.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
Full word&Short-chain positions $(p,q)$&$T^\vee$&$B^\vee$&$D^\vee$&$C$\\
\midrule
$\mathtt{01010101}$&$(1,2),(3,4),(5,6)$&1&3&1&2\\
$\mathtt{01011001}$&$(3,5),(3,6),(4,5),(4,6)$&0&4&4&4\\
$\mathtt{01100101}$&$(1,3),(1,4),(2,3),(2,4)$&0&4&4&4\\
$\mathtt{01101001}$&$(1,5),(1,6),(2,5),(2,6)$&0&4&4&4\\
Any other word&none&0&0&0&0\\
\midrule
Total&&1&15&13&14\\
\bottomrule
\end{tabular}
\caption{Complete Euler word characters. For $D$, remove $(1,2)$ and
$(5,6)$ from the first row.}\label{tab:allflags}
\end{table}

Both deleted flags have the alternating word. We have thus proved,
including all vanishing coefficients,
\begin{equation}\label{eq:threechars}
 \boxed{\ \chE(T^\vee)=a,\qquad
 \chE(B^\vee)=P+3a,\qquad
 \chE(D^\vee)=P+a.\ }
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The simple module of Lemma~\ref{lem:simple} and
\eqref{eq:heckechar}, through the full-algebra Cartan pairing of
Section~\ref{sec:canonical}, give a specialized dual canonical basis
element $b^*$ with word character $C$.
If $\delta_M=b^*$, homogeneity forces $\underline{\dim}M=(4,4)$, and
\eqref{eq:GLSpairing}--\eqref{eq:canonicalpairing} force
$\chE(M)=C$ on every word. Section~\ref{sec:reduction} then makes
$M^\vee$ an algebra satisfying Proposition~\ref{prop:classification}.
By that proposition and Remark~\ref{rem:flagpreservation}, its dual
has one of the three characters in \eqref{eq:threechars}.
Their alternating coefficients are $1,3,1$, respectively, whereas
that of $C$ is $2$. This is a contradiction.
\end{proof}

\section{Realization in types \texorpdfstring{$A_5$ and $D_4$}{A5 and D4}}\label{sec:tame}

Throughout Sections~\ref{sec:tame}--\ref{sec:tame-exhaustion}, let
$\Lambda=\Pi(A_5)$ or $\Pi(D_4)$ over $\C$. Let $N$ be the
maximal unipotent subgroup of the corresponding simply connected
group, and set $\n=\operatorname{Lie}N$. Identify $U(\n)^*_{\mathrm{gr}}$
with $\C[N]$ and write
$\mathbf B^*$ for its specialized dual canonical basis. The arrow
ideals of these Dynkin preprojective algebras are nilpotent, so every
finite-dimensional $\Lambda$-module is nilpotent. With the
normalization in \eqref{eq:GLSpairing},
\[
 \delta_{M\oplus M'}=\delta_M\delta_{M'},\qquad \delta_0=1.
\]
For an irreducible component $Z$ of a $\Lambda$-module variety,
let $\rho_Z$ be its generic evaluation. These functions form the
dual semicanonical basis.

A module $M$ is \emph{rigid} if
$\operatorname{Ext}^1_\Lambda(M,M)=0$. The stable category
$\underline{\operatorname{mod}}\Lambda$ has the same objects as
$\operatorname{mod}\Lambda$; its morphisms are module homomorphisms
modulo those factoring through projective modules. We write
$\underline{\End}_\Lambda(M)$ for its endomorphism algebra.
A module is \emph{projective-free} if it has no nonzero projective
direct summand. Each stable isomorphism class has a projective-free
representative, unique up to isomorphism by Krull--Schmidt.
Here $\Lambda$ is self-injective, so projective and injective modules
coincide. The suspension $\Sigma$ in the stable category is induced
by the cosyzygy $I(M)/M$, where $I(M)$ is the minimal injective
envelope; $\tau$ denotes Auslander--Reiten translation.

The tubular descriptions use weighted projective lines of weights
$(p_1,p_2,p_3)=(2,3,6)$ for $A_5$ and $(3,3,3)$ for $D_4$.
Their grading group and degree map are
\[
 \mathbb L=\langle\vec x_1,\vec x_2,\vec x_3
 \mid p_1\vec x_1=p_2\vec x_2=p_3\vec x_3=\vec c\rangle,
 \qquad
 \deg\vec x_i=\frac{\operatorname{lcm}(p_1,p_2,p_3)}{p_i}.
\]
Thus $\vec c$ is the common multiple element. The slope of a
positive-rank sheaf is its degree divided by its rank; torsion
sheaves have slope $\infty$. Write $\mathcal O$ for the structure
sheaf and $\mathcal O(\vec a)$ for its twist by
$\vec a\in\mathbb L$. An \emph{ordinary point} is a
nonweighted point of the line. Its torsion sheaves form a
homogeneous tube, that is, a tube of rank one. The quasi-length
of an object is its composition length within its tube; a mouth
has quasi-length one.
For $s\in\mathbb Q\cup\{\infty\}$, write $Q_{s,\xi}[r]$ for
the projective-free $\Lambda$-module corresponding to the
indecomposable of quasi-length $r$ in the ordinary tube indexed by
$\xi$ at slope $s$, and put $Q_{s,\xi}[0]=0$.

\begin{theorem}\label{thm:tame-realization}
Every element of $\mathbf B^*$ is $\delta_M$ for a finite-dimensional
$\Lambda$-module $M$. More precisely, let $Z$ be an irreducible
component. If its generic module is rigid, choose that module $R$
and put $c_Z=\delta_R$. Otherwise its generic decomposition is
\begin{equation}\label{eq:tame-generic-decomposition}
 R\oplus Q_{s,\xi_1}[1]\oplus\cdots\oplus Q_{s,\xi_n}[1],
\end{equation}
where $R$ is rigid, $n\geq1$, and the $\xi_i$ are pairwise distinct
general ordinary points. For a general ordinary point $\xi$, put
\[
 c_Z=\delta_{R\oplus Q_{s,\xi}[n]}.
\]
Then the $c_Z$, as $Z$ runs through all irreducible components in all
dimension vectors, are precisely the elements of $\mathbf B^*$,
without repetitions.
\end{theorem}

\subsection{Tubular structure and generic components}

The stable categories of $\operatorname{mod}\Pi(A_5)$ and
$\operatorname{mod}\Pi(D_4)$ are triangle equivalent to the cluster
categories of the weighted projective lines above
\cite[Theorem~3.1(c), Sections~3.2.1 and~3.2.3]{BG12}.
The Frobenius subcategory in the cited theorem consists of modules
whose restrictions to the original path algebra are direct sums of
summands of a selected terminal module. In the two examples this
terminal module contains all $15$, respectively all $12$,
indecomposable path-algebra modules. Every $\Lambda$-module
therefore belongs to that subcategory, so the equivalences
apply to the whole stable categories. These categories are
$2$-Calabi--Yau: there are bifunctorial dualities
\[
 \operatorname{Hom}(X,\Sigma Y)
 \simeq D\operatorname{Hom}(Y,\Sigma X),
 \qquad D=\operatorname{Hom}_{\C}(-,\C).
\]
Consequently $\tau\simeq\Sigma$. In an ordinary tube both
functors fix each indecomposable isomorphism class.

The classification in \cite[Theorem~6.6, Corollary~6.7 and
pp.~181--182]{GS03} gives the generic decompositions in
Theorem~\ref{thm:tame-realization}. Indecomposable generic components
are rigid or are families of ordinary mouths. When an ordinary
family occurs, all nonprojective factors have the same slope,
and the remaining rigid factors belong to exceptional tubes at
that slope. Projective factors may occur in $R$. The criterion for
a direct-sum family to be an irreducible component is generic
Ext-orthogonality of its summands; the generic evaluation on that
component is the product of the summands' generic evaluations
\cite[Section~2.6 and Corollary~7.5]{GLS05}.

Different tubes at one slope are Hom- and Ext-orthogonal in the
hereditary category of semistable sheaves. The Ext space in the
cluster category is the sum of the hereditary Ext space and the
dual of the one in the reverse direction. Thus the rigid part of
\eqref{eq:tame-generic-decomposition} satisfies
\begin{equation}\label{eq:tame-orthogonality}
 \operatorname{Ext}^1_\Lambda(R,Q_{s,\xi}[r])=0
 \quad\text{for every ordinary $\xi$ and every $r\geq1$.}
\end{equation}
Projective summands satisfy this equality as well.

For an object $T$, let $\operatorname{add}(T)$ consist of the
direct summands of finite direct sums of copies of $T$; $T$ is
\emph{basic} if its indecomposable summands are pairwise
nonisomorphic. A rigid object $T$ is cluster-tilting if
$\operatorname{Ext}^1(T,X)=0$ is equivalent to
$X\in\operatorname{add}(T)$.
A cluster-tilting module is \emph{reachable} if it is obtained
from a fixed GLS cluster-tilting module by finitely many mutations.
A tubular autoequivalence can carry any slope to the torsion
slope \cite[Theorem~7.5]{BKL10}. At that slope let
$\mathcal S_i$ be the unique simple sheaf in the $i$th exceptional
tube for which $\Hom(\mathcal O,\mathcal S_i)\ne0$.
Write $\mathcal S_i^{[j]}$ for the indecomposable of quasi-length
$j$ with top $\mathcal S_i$. The squid tilting object is
\begin{equation}\label{eq:squid}
 T_{\mathrm{sq}}=\mathcal O\oplus\mathcal O(\vec c)
 \oplus R_{\mathrm{sq}},\qquad
 R_{\mathrm{sq}}=
 \bigoplus_{i=1}^3\bigoplus_{j=1}^{p_i-1}\mathcal S_i^{[j]}.
\end{equation}
There are two arrows from $\mathcal O$ to $\mathcal O(\vec c)$
in its endomorphism quiver \cite[Sections~3.1 and~4.1]{FG20}.
Precomposition makes $\operatorname{Ext}^1(T_{\mathrm{sq}},-)$
a left $\End(T_{\mathrm{sq}})^{\mathrm{op}}$-module, reversing
these arrows. Accordingly $\mathcal O$ is the sink and
$\mathcal O(\vec c)$ the source of the active Kronecker pair.

The Frobenius category $\operatorname{mod}\Lambda$ is stably
$2$-Calabi--Yau and has a GLS cluster-tilting object. Every rigid
$\Lambda$-module is therefore a direct summand of a cluster-tilting
module \cite[Theorem~I.1.8(b)]{BIRS07}.
Under the tubular equivalence, the stable image of such a completion
corresponds to a tilting sheaf \cite[Proposition~2.3]{BKL10}.
The tilting graph is connected
\cite[Proposition~8.7 and Theorem~8.8]{BKL10}.
Adjoining all projective-injective summands lifts its mutations to
$\operatorname{mod}\Lambda$ \cite[Proposition~I.1.5]{BIRS07}.
Thus the completion and the pullback of $T_{\mathrm{sq}}$ are
reachable from the fixed GLS object.

\section{Actual characters in an ordinary tube}\label{sec:tame-characters}

Fix an ordinary tube and abbreviate $Q_{s,\xi}[r]$ to $Q[r]$.
Its Auslander--Reiten triangles have middle term
$Q[r-1]\oplus Q[r+1]$ \cite[Proposition~2.4]{BKL10}.

\begin{lemma}\label{lem:tame-actual-ar}
The Auslander--Reiten sequences in $\operatorname{mod}\Lambda$
are
\begin{equation}\label{eq:tame-actual-ar}
 0\longrightarrow Q[r]\longrightarrow Q[r-1]\oplus Q[r+1]
 \longrightarrow Q[r]\longrightarrow0,\qquad r\geq1.
\end{equation}
\end{lemma}
\begin{proof}
Both the actual Auslander--Reiten translate $\tau Q[r]$ and
$Q[r]$ are projective-free. Their stable isomorphism lifts to an
actual isomorphism: a stable isomorphism gives an isomorphism
after adjoining projective summands, which cancel by
Krull--Schmidt. This identifies the left endpoint.

Only projective-injective summands can disappear from the middle
term upon stabilization. Suppose an indecomposable such summand
$P$ occurs. A component of the minimal right-almost-split map
is an irreducible map $P\to Q[r]$. An irreducible map of modules
is either monic or epic. A monomorphism from the injective module
$P$ splits, so this map is epic. Its nonzero kernel contains the
essential simple socle $S$ of $P$, giving a factorization
\[
 P\twoheadrightarrow P/S\xrightarrow{h}Q[r].
\]
The first map is not a section. Irreducibility forces $h$ to be
a retraction. Since $P/S$ has simple top, it is indecomposable;
the retraction onto the nonzero module $Q[r]$ is therefore an
isomorphism.

The resulting exact sequence identifies $Q[r]$ with $\Sigma S$
in the stable category. The doubled Dynkin quiver has no loops,
so $\operatorname{Ext}^1_\Lambda(S,S)=0$, and $\Sigma S$ is
rigid. But $\Sigma Q[r]\simeq Q[r]$, and the stable identity of
the nonprojective module $Q[r]$ gives a nonzero element of
$\operatorname{Ext}^1_\Lambda(Q[r],Q[r])$. This contradiction
excludes $P$ and proves \eqref{eq:tame-actual-ar}.
\end{proof}

\begin{lemma}\label{lem:tame-hom-linear}
For every rigid module $T$ and every $r\geq0$,
\begin{equation}\label{eq:tame-hom-linear}
 \dim\Hom_\Lambda(T,Q[r])=r\dim\Hom_\Lambda(T,Q[1]).
\end{equation}
Moreover,
\begin{equation}\label{eq:tame-injective}
 I(Q[r])\simeq I(Q[1])^{\oplus r},\qquad
 0\longrightarrow Q[r]\longrightarrow I(Q[r])
 \longrightarrow Q[r]\longrightarrow0.
\end{equation}
\end{lemma}
\begin{proof}
For $r\geq1$ the nonrigid indecomposable $Q[r]$ cannot be a
summand of $T$. Every map $T\to Q[r]$ is therefore a
nonretraction and factors through the right-almost-split map in
\eqref{eq:tame-actual-ar}. Applying $\Hom_\Lambda(T,-)$ gives
\[
 0\longrightarrow\Hom_\Lambda(T,Q[r])
 \longrightarrow\Hom_\Lambda(T,Q[r-1]\oplus Q[r+1])
 \longrightarrow\Hom_\Lambda(T,Q[r])\longrightarrow0.
\]
If $h_r=\dim\Hom_\Lambda(T,Q[r])$, then
$h_{r+1}-h_r=h_r-h_{r-1}$ and $h_0=0$. Hence every successive
difference is $h_1$, which proves \eqref{eq:tame-hom-linear}.
Taking for $T$ the projective covers of the vertex simples gives
$\underline{\dim}Q[r]=r\underline{\dim}Q[1]$.

Every vertex simple is rigid because the quiver has no loops.
Taking these simples for $T$ shows that each socle multiplicity
of $Q[r]$ is $r$ times the corresponding multiplicity of $Q[1]$.
The injective envelope is determined by these multiplicities,
proving $I(Q[r])\simeq I(Q[1])^{\oplus r}$.
The quotient $I(Q[r])/Q[r]$ has no projective summand: such a
summand would lift and split off from the envelope, giving a
nonzero direct summand disjoint from its essential submodule
$Q[r]$. Its stable class is $\Sigma Q[r]\simeq Q[r]$.
Krull--Schmidt cancellation for projective-free modules now gives
$I(Q[r])/Q[r]\simeq Q[r]$, proving the exact sequence. In particular,
\begin{equation}\label{eq:tame-dimension}
 \underline{\dim}I(Q[1])=2\underline{\dim}Q[1].
\end{equation}
\end{proof}

\subsection{Full indices and the character formula}

Let $T=\bigoplus_{i=1}^mT_i$ be a reachable basic cluster-tilting
module containing every indecomposable projective. Order its
nonprojective summands first, and let $m_{\mathrm{mut}}$ be their number. These
are the mutable vertices; the remaining projective vertices are
frozen. Put $x_i=\delta_{T_i}$ and
\[
 A_T=\End_\Lambda(T)^{\mathrm{op}},\qquad
 H_T=(\dim\Hom_\Lambda(T_i,T_j))_{i,j=1}^m,
 \qquad B(T)=H_T^{-t}.
\]
The algebra $A_T$ has finite global dimension
\cite[pp.~4--5]{GLSChamber}. Let $K_0(A_T)$ be the Grothendieck
group of its finite-dimensional modules, with relations from
short exact sequences. Its simple classes form an integral
basis, and finite projective resolutions express
them as integral combinations of the indecomposable projective
classes. The $(i,j)$ entry of the Cartan matrix is
$\dim\epsilon_iA_T\epsilon_j=\dim\Hom_\Lambda(T_i,T_j)$,
where $\epsilon_i$ is the primitive idempotent corresponding to $T_i$.
Thus $H_T$ gives a surjective
endomorphism of $\Z^m$, so $H_T\in\operatorname{GL}_m(\Z)$.
The first $m_{\mathrm{mut}}$ columns of $B(T)$ form the extended exchange matrix
$\widetilde B$; these columns are linearly independent.

All exponent and dimension vectors below are columns. Write
$f_1,\ldots,f_m$ for the standard basis of the full exponent
lattice $\Z^m$, and $e_1,\ldots,e_{m_{\mathrm{mut}}}$ for that of the mutable
lattice $\Z^{m_{\mathrm{mut}}}$. For $a=(a_i)_{i=1}^m$, set
$x^a=\prod_{i=1}^m x_i^{a_i}$. Define
\[
 h_M=(\dim\Hom_\Lambda(T_i,M))_{i=1}^m,\qquad
 g_M^T=H_T^{-1}h_M=B(T)^t h_M.
\]
The left $A_T$-module
$E_T(M)=\operatorname{Ext}^1_\Lambda(T,M)$ has the action induced
by precomposition. Its projective-vertex coordinates vanish.
For $e\in\Z_{\geq0}^{m_{\mathrm{mut}}}$, let $\operatorname{Gr}_eE_T(M)$ be the
variety of submodules of dimension vector $e$, with zero
coordinates at projective vertices, and put
\[
 F_M^T(y)=\sum_{e\in\Z_{\geq0}^{m_{\mathrm{mut}}}}
 \chi(\operatorname{Gr}_eE_T(M))y^e,
 \qquad y^e=\prod_{j=1}^{m_{\mathrm{mut}}} y_j^{e_j}.
\]
A Laurent expression $x^gF(\widehat y)$ with
$\widehat y_j=x^{\widetilde B e_j}$ and $F(0)=1$ is
\emph{pointed of full degree} $g$. The full character formula
\cite[Theorem~4 and equation~(6.7)]{GLSChamber} is
\begin{equation}\label{eq:tame-actual-cc}
 \delta_M=x^{g_M^T}F_M^T(\widehat y),
 \qquad \widehat y_j=x^{\widetilde B e_j}.
\end{equation}
Its constant $F$-coefficient is $1$, since the zero submodule is
a point. Lemma~\ref{lem:tame-hom-linear}, applied to each $T_i$,
gives
\begin{equation}\label{eq:tame-full-index-linear}
 g_{Q[r]}^T=r g_{Q[1]}^T.
\end{equation}

The full degree also has an actual-module presentation. Choose
a right $\operatorname{add}(T)$-approximation $T^0\to M$, meaning
that every map from an object of $\operatorname{add}(T)$ to $M$
factors through it. Adjoining a projective cover makes this map
surjective; let $T^1$ be its kernel. Applying $\Hom_\Lambda(T,-)$
to $0\to T^1\to T^0\to M\to0$ gives
$\operatorname{Ext}^1_\Lambda(T,T^1)=0$, because the map on Hom
spaces is onto and $\operatorname{Ext}^1_\Lambda(T,T^0)=0$.
The cluster-tilting property implies $T^1\in\operatorname{add}(T)$.
If $a_0,a_1\in\Z_{\geq0}^m$ record the multiplicities of the
summands of $T$ in $T^0,T^1$, respectively, the same Hom sequence
gives
\begin{equation}\label{eq:tame-actual-index}
 h_M=H_T(a_0-a_1),\qquad g_M^T=a_0-a_1.
\end{equation}
After stabilization, the difference of the two summand-class
vectors is its stable index. It is obtained from $g_M^T$ by
deleting the original projective coordinates.

\begin{proposition}\label{prop:tame-chebyshev}
Put $b=\delta_{Q[1]}$ and $p=\delta_{I(Q[1])}$, and define
\begin{equation}\label{eq:tame-S-recurrence}
 S_0(b,p)=1,\quad S_1(b,p)=b,\quad
 S_{r+1}(b,p)=bS_r(b,p)-pS_{r-1}(b,p).
\end{equation}
Then, for all $r\geq0$,
\begin{equation}\label{eq:tame-S-formula}
 \delta_{Q[r]}=S_r(b,p)
 =\sum_{k=0}^{\lfloor r/2\rfloor}
 (-1)^k\binom{r-k}{k}p^k b^{r-2k}.
\end{equation}
\end{proposition}
\begin{proof}
The Dynkin preprojective module category satisfies the
constructible-cones hypothesis of the Frobenius refined
multiplication formula \cite[Example~3.3(1)]{KPQ23}.
Apply that formula \cite[Theorem~3.6]{KPQ23} to the line spanned
by the Auslander--Reiten extension \eqref{eq:tame-actual-ar}.
Its projectivization is one point, and its middle term contributes
$\delta_{Q[r-1]}\delta_{Q[r+1]}$.

To compute the complementary locus, work in the stable category
and write the Auslander--Reiten triangle for an indecomposable
$Z$ as
\[
 \Sigma Z\longrightarrow Y\xrightarrow{\beta}Z
 \xrightarrow{\varepsilon}\Sigma^2Z.
\]
Let $A=\End(\Sigma Z)$ in that category. The $2$-Calabi--Yau
pairing defines the linear form
$\ell(\eta)=\langle\varepsilon,\eta\rangle_{Z,\Sigma Z}$ on $A$.
If $\eta\in\rad A$, then $\Sigma^{-1}\eta:Z\to Z$ is not a
retraction and has the form $\beta f$ for a map $f:Z\to Y$.
Naturality of the pairing gives
\[
 \ell(\eta)
 =\langle\varepsilon\beta,\Sigma f\rangle_{Y,\Sigma Z}=0.
\]
Here $\varepsilon\beta=0$ because these maps are consecutive
arrows of a triangle. The extension $\varepsilon$ is nonzero,
so nondegeneracy gives $\ell\ne0$. The finite-dimensional
local complex algebra $A$ has $A/\rad A\simeq\C$; hence
$\ker\ell=\rad A$. Its complementary projective locus is
$\mathbb P(A^\times)$, where $A^\times$ is the group of units.
Every unit line has a unique representative $1+u$ with
$u\in\rad A$. Therefore this locus is an affine space
isomorphic to $\rad A$ and has Euler characteristic one.

Take $Z=Q[r]$, for which $\Sigma Z\simeq Z$.
The units above are stable isomorphisms and have zero stable
cones, so their actual extension middle terms are
projective-injective. For such an extension
\[
 0\longrightarrow Q[r]\longrightarrow P'
 \longrightarrow Q[r]\longrightarrow0,
\]
injectivity of $P'$ extends the embedding of $Q[r]$ to a map
$I(Q[r])\to P'$. Essentiality of $Q[r]\subset I(Q[r])$ makes
this extension injective, and injectivity of $I(Q[r])$ makes it
split. Thus $P'=I(Q[r])\oplus P''$, with quotient
$(I(Q[r])/Q[r])\oplus P''\simeq Q[r]\oplus P''$.
The prescribed quotient is the indecomposable nonprojective
module $Q[r]$, so $P''=0$. The second term in the multiplication
formula is consequently $\delta_{I(Q[r])}=p^r$.

Writing $C_r=\delta_{Q[r]}$, the formula gives
\begin{equation}\label{eq:tame-Cassini}
 C_r^2=C_{r-1}C_{r+1}+p^r,\qquad C_0=1,\quad C_1=b.
\end{equation}
For the polynomials defined in \eqref{eq:tame-S-recurrence},
\begin{align*}
 S_r^2-S_{r-1}S_{r+1}
 &=S_r(S_r-bS_{r-1})+pS_{r-1}^2\\
 &=p(S_{r-1}^2-S_{r-2}S_r)\qquad(r\geq2).
\end{align*}
At $r=1$ this difference is $b^2-(b^2-p)=p$, so it equals
$p^r$ for every $r\geq1$. Equation~\eqref{eq:tame-Cassini} at
$r=1$ gives $C_2=b^2-p=S_2$. If $C_{r-1}=S_{r-1}$ and
$C_r=S_r$, subtracting the two identities yields
\[
 C_{r-1}(C_{r+1}-S_{r+1})=0.
\]
The ring $\C[N]$ is a domain. Each $C_{r-1}$ is nonzero by
\eqref{eq:tame-actual-cc}: the constant $F$-term has coefficient
$1$, and the independent exchange columns separate its exponent
from the other terms. Thus induction gives $C_r=S_r$ for all $r$.

The recurrence and its initial values imply the formal identity
\[
 \sum_{r\geq0}S_r(b,p)t^r
 =\frac1{1-bt+pt^2}
 =\sum_{m\geq0}(bt-pt^2)^m.
\]
In the $m$th summand, choosing $k$ factors $-pt^2$ gives
$(-1)^k\binom mk p^k b^{m-k}t^{m+k}$. The coefficient of $t^r$
has $m=r-k$ and $0\leq k\leq\lfloor r/2\rfloor$, proving
the binomial formula in \eqref{eq:tame-S-formula}.
\end{proof}

\section{Canonical basis membership}\label{sec:tame-canonical}

\subsection{The regular Kronecker polynomial}

Let $\mathcal Q_\xi[n]$ be the indecomposable torsion sheaf of
length $n$ at an ordinary point $\xi$. After carrying its slope
to $\infty$, the stable image of $Q_{s,\xi}[n]$ is
$\mathcal Q_\xi[n]$. Choose a local scalar coordinate
$\lambda_\xi$ for $\xi$. At the sink and source of the squid's
Kronecker pair, the associated regular representation is
$(I,J_n(\lambda_\xi))$, of dimension $(n,n)$; the exceptional
coordinates vanish, as the presentation
\eqref{eq:ordinary-squid-presentation} below verifies.

\begin{lemma}\label{lem:tame-F}
Order the two vertices as sink, source. The $F$-polynomial of the
regular representation $(I,J_n(\lambda_\xi))$ is
\begin{equation}\label{eq:tame-F}
 F_n(u,v)=
 \sum_{0\leq l\leq e\leq n}
 \binom e l\binom{n-l}{e-l}u^e v^l.
\end{equation}
\end{lemma}
\begin{proof}
Write $J_n(\lambda_\xi)=\lambda_\xi I+N$ and choose a basis
$v_1,\ldots,v_n$ with $Nv_i=v_{i+1}$ for $i<n$ and $Nv_n=0$.
A subrepresentation is a pair $U\subseteq V\subseteq\C^n$
with $\dim U=l$, $\dim V=e$, and $NU\subseteq V$.
The diagonal action $v_i\mapsto t^i v_i$ preserves these
conditions, since it rescales $N$ by $t$. Its fixed subspaces
are exactly the coordinate subspaces.

The ambient product of Grassmannians is partitioned into
attracting Schubert cells, each contracted by this action to one
coordinate pair. The subrepresentation variety is closed and
invariant. Its intersection with a cell is either empty or is
contracted to that coordinate pair: the action on the cell
extends to $t=0$, and closedness keeps the limit in the
intersection. The nonempty intersection therefore has Euler
characteristic one. Additivity of the Euler characteristic
reduces the calculation to counting fixed pairs. This argument
uses the Euler characteristic of complex algebraic varieties;
ordinary and compactly supported Euler characteristics agree.

Mark position $i$ by $A$ if $v_i\in U$, by $B$ if
$v_i\in V\setminus U$, and by $C$ otherwise. There are $l$
letters $A$, $e-l$ letters $B$, and $n-e$ letters $C$.
The condition $NU\subseteq V$ excludes exactly the adjacent
pattern $AC$; the last position imposes no further condition
because $Nv_n=0$. The $e-l$ letters $B$ delimit $e-l+1$ gaps.
Within each gap every $C$ precedes every $A$. Distributing the
$l$ copies of $A$ and the $n-e$ copies of $C$ independently
among these gaps gives
\[
 \binom{l+(e-l)}{e-l}
 \binom{(n-e)+(e-l)}{e-l}
 =\binom e l\binom{n-l}{e-l}.
\]
These counts include $l=0$, $e=l$, and $e=n$. The empty
representation gives $F_0=1$; outside $0\leq l\leq e\leq n$
the subrepresentation variety is empty. This proves every
coefficient in \eqref{eq:tame-F}.
\end{proof}

\subsection{Quantum bases, freezing, and valuations}

A quantum seed $t$ consists of quantum variables
$x_1,\ldots,x_m$, mutable and frozen vertex sets, an extended
exchange matrix $\widetilde B$, and an integral skew-symmetric
matrix $\Omega_t$. Order the $m_{\mathrm{mut}}$ mutable vertices first. We use
the compatible convention
\[
 \Omega_t\widetilde B=\begin{pmatrix}D\cr0\end{pmatrix},
 \qquad D=\operatorname{diag}(d_1,\ldots,d_{m_{\mathrm{mut}}}),\quad d_i>0.
\]
In particular $\widetilde B$ has rank $m_{\mathrm{mut}}$. With standard bases
$f_1,\ldots,f_m$ of $\Z^m$ and $e_1,\ldots,e_{m_{\mathrm{mut}}}$ of $\Z^{m_{\mathrm{mut}}}$,
the based quantum torus has monomials $x^a$ and multiplication
\[
 x^a*x^b=q^{\lambda_t(a,b)/2}x^{a+b},
 \qquad \lambda_t(a,b)=a^t\Omega_t b.
\]
Its coefficient ring is $\Z[q^{\pm1/2}]$. A dot denotes the
commutative product on the underlying Laurent polynomial module,
so $x^a\cdot x^b=x^{a+b}$. Quantum pointed expressions are
written with this dot:
\[
 x^g\cdot F(\widehat y),\qquad
 \widehat y_j=x^{\widetilde B e_j},\qquad F(0)=1.
\]
Their full degree is $g$. The order on degrees is given by
$g'\preceq_t g$ if $g'=g+\widetilde B e$ for some
$e\in\Z_{\geq0}^{m_{\mathrm{mut}}}$; independence of the columns makes this a
partial order. Thus $g$ is the unique leading degree of the
pointed expression. Its $F$-support is the set of indices $j$
for which a monomial with nonzero coefficient in $F$ has a
positive $j$th exponent.

The localized upper quantum cluster algebra $\mathcal U_q(t)$
is the intersection, in the ambient skew field, of the based
Laurent tori of all seeds obtained from $t$ by mutation at mutable
vertices. Original frozen variables are invertible in this
algebra. For the reachable unipotent seeds used here, the cluster
and upper algebras agree and have a unique common triangular
basis \cite[Theorems~1.1 and~1.7]{QinAnalogs}; denote it by
$\mathbf L$. This is the basis which is triangular in every
reachable seed, with leading coefficient $1$ and bar-invariant
elements, where the bar sends $q^{1/2}$ to $q^{-1/2}$ and fixes
each based monomial. By \cite[Theorem~9.5.1]{QinCanonical},
$\mathbf L$ is the rescaled localized dual canonical basis.
Each such seed $t$ is injective-reachable: there is a
mutation-equivalent seed whose mutable variables have leading
degrees, computed in $t$, with mutable columns $-I_{m_{\mathrm{mut}}}$, up to permutation.
Thus the freezing and similarity results cited below apply.

For a nonzero Laurent polynomial $f$ in seed $t$, define
\[
 \nu_j^t(f)=\min\{a_j:\text{the coefficient of $x^a$ in $f$
 is nonzero}\},\qquad \nu_j^t(0)=+\infty.
\]
Freezing a set $J$ of mutable vertices gives a seed
$t'=\mathfrak f_Jt$ with the same variables and with the columns
indexed by $J$ deleted from $\widetilde B$. Its frozen set is
the union of $J$ and the original frozen set. On a pointed
expression, $\mathfrak f_J$ retains the terms whose mutable
exponent vector $e$ satisfies $e_j=0$ for every $j\in J$.
The resulting elements $\mathfrak f_J\mathbf L$ form the
common triangular basis of $\mathcal U_q(t')$
\cite[Theorem~3.17]{QinAnalogs}.

Define the partial compactification $\overline{\mathcal U}_q(t')$
to consist of the elements of $\mathcal U_q(t')$ having
nonnegative valuation at every frozen vertex in every reachable
seed of $t'$. Mutation at a vertex other than $j$ preserves
$\nu_j$ \cite[Lemma~2.12]{QinAnalogs}, so the frozen inequalities
can be checked in one seed. Moreover, a pointed upper-cluster
element whose $F$-support omits a mutable vertex $j$ has
$\nu_j\geq0$ \cite[Lemma~2.13]{QinAnalogs}.
The comparison with the ambient basis is
\begin{equation}\label{eq:tame-freezing-intersection}
 (\mathfrak f_J\mathbf L)\cap\overline{\mathcal U}_q(t')
 =\mathbf L\cap\overline{\mathcal U}_q(t'),
 \qquad t'=\mathfrak f_Jt,
\end{equation}
by \cite[Corollary~3.19(3)]{QinAnalogs}. The same valuation
statements hold at $q=1$.

\begin{lemma}\label{lem:tame-original-frozen}
Every $f\in\C[N]$ has nonnegative valuation at every original
frozen vertex in every reachable seed.
\end{lemma}
\begin{proof}
The coordinate ring $\C[N]$ is generated, as an ordinary
algebra, by the reachable cluster variables and the original
projective variables. The projective coefficients are polynomial
coefficients; they are inverted only in the localized cell
\cite[arXiv v4, Theorem~3.5 and Section~3.6]{GLS07}.
Fix an original frozen vertex $j$. Each generator is a variable
in some reachable seed, where its $j$th valuation is $0$ or $1$.
Every mutation connecting this seed to any other reachable seed
is at a vertex different from $j$. Valuation invariance therefore
gives a nonnegative $j$th valuation for that generator in every
seed. For Laurent polynomials,
\[
 \nu_j(fg)=\nu_j(f)+\nu_j(g),\qquad
 \nu_j(f+g)\geq\min\{\nu_j(f),\nu_j(g)\}.
\]
The product equality follows by multiplying the nonzero lowest
$j$-degree coefficients in the Laurent polynomial domain.
The sum inequality follows by collecting equal exponents.
Consequently every polynomial in the generators has nonnegative
$j$th valuation, proving the assertion.
\end{proof}

\subsection{The full coefficient comparison}

\begin{lemma}\label{lem:full-coefficient-comparison}
Let $t$ be a reachable quantum seed associated with $\Pi(A_5)$
or $\Pi(D_4)$ whose stable cluster-tilting object is the squid
$T_{\mathrm{sq}}$ in \eqref{eq:squid}. Let
$Q=Q_{s,\xi}[n]$ be the projective-free module whose stable image
is the ordinary torsion sheaf $\mathcal Q_\xi[n]$.
Freeze the set $J$ of vertices of $R_{\mathrm{sq}}$, and write
$t'=\mathfrak f_Jt$. Order its two mutable vertices as
$\mathcal O,\mathcal O(\vec c)$ and put
\[
 \widetilde B'=\begin{pmatrix}B_K\\C\end{pmatrix},
 \qquad B_K=\begin{pmatrix}0&2\\-2&0\end{pmatrix}.
\]
The rows of $C$ include both the newly frozen vertices and the
original projective vertices. Let
$g_n=\bigl(\begin{smallmatrix}-n\\n\\g_{n,\mathrm{fr}}\end{smallmatrix}\bigr)$
be the full degree of $\delta_Q$, where $g_{n,\mathrm{fr}}$ records
all frozen coordinates of $t'$. Then the common triangular basis
of $\mathcal U_q(t')$ contains a $g_n$-pointed element $c_n$ with
\[
 c_n\big|_{q^{1/2}=1}=\delta_Q.
\]
The quantum and classical Laurent supports coincide. Moreover,
$c_n$ belongs to the ambient common triangular basis, and
$\delta_Q$ belongs to the original dual canonical basis
$\mathbf B^*$.
\end{lemma}

\begin{proof}
Use $z^a$ for source based monomials and $x^a$ for target based
monomials. The source variables $U_1,U_2,P_0,P_1$ are the
normalized versions of Lampe's Kronecker variables, with
$P_0,P_1$ frozen. Let $f_1,f_2,f_{P_0},f_{P_1}$ be the
standard basis of its exponent lattice, in that order. Its
matrices are
\begin{equation}\label{eq:source-seed-matrices}
 \widetilde B_0=
 \begin{pmatrix}0&2\\-2&0\\0&-1\\1&0\end{pmatrix},
 \qquad
 \Omega_0=
 \begin{pmatrix}
 0&-2&0&-2\\
 2&0&2&0\\
 0&-2&0&-4\\
 2&0&4&0
 \end{pmatrix}.
\end{equation}
The exchange matrix is given in
\cite[Section~2.3]{Lampe2011}, and the skew matrix follows from
the commutation relations in \cite[Section~4.1]{Lampe2011}.
Multiplying the displayed matrices gives
\[
 \Omega_0\widetilde B_0=
 \begin{pmatrix}2&0\\0&2\\0&0\\0&0\end{pmatrix}.
\]
Thus $\lambda_0(a,b)=a^t\Omega_0 b$ has compatibility
multipliers $(2,2)$, and $\widetilde B_0$ has full column rank.

Let $\Omega'$ be the target skew matrix. If its active
compatibility multipliers are $d_1,d_2$, then
\[
 (\widetilde B')^t\Omega'\widetilde B'
 =B_K^t\operatorname{diag}(d_1,d_2)
 =\begin{pmatrix}0&-2d_2\\2d_1&0\end{pmatrix}.
\]
The left side is skew-symmetric, so $d_1=d_2$. Write $d$ for
this common positive integer and set $\rho=d/2$.
The source and target principal exchange matrices are $B_K$,
with symmetrizers $(1,1)$. They satisfy the similarity conditions
of \cite[Definition~4.1]{QinAnalogs} with parameter change
$q^{1/2}\mapsto q^{\rho/2}$. The target has full column rank,
since $\det B_K=4$.

Let $D_n$ be the pointed normalization of Lampe's dual canonical
element $B[n,0,0,n]$; the four entries are its exponents in
Lampe's ordered Poincar\'e--Birkhoff--Witt root-vector
parametrization. The source seed
is a quantum unipotent subgroup seed for
$w=\sigma_1\sigma_2\sigma_1\sigma_2$, where $\sigma_1,\sigma_2$ are the
simple reflections for the Kronecker Cartan matrix. Applying
\cite[Theorem~9.5.1]{QinCanonical} to this source algebra places
$D_n$ in its localized common triangular basis. Define
\[
 m_n=\begin{pmatrix}-n\\n\\n\\0\end{pmatrix},\qquad
 y_1=z^{\widetilde B_0 e_1}=P_1\cdot U_2^{-2},\qquad
 y_2=z^{\widetilde B_0 e_2}=U_1^2\cdot P_0^{-1},
\]
where $e_1,e_2$ are the standard basis of the common active
lattice $\Z^2$. Formula~(31) of
\cite[Theorem~5.3]{Lampe2011}, normalized at its $k=n,l=0$
term, reads
\begin{equation}\label{eq:rank-two-pointed-source}
 D_n=z^{m_n}\cdot
 \sum_{0\leq l\leq e\leq n}a_{n;e,l}(q)y_1^e y_2^l.
\end{equation}
Its coefficients are nonzero nonnegative Laurent polynomials in
$q^{1/2}$, with $a_{n;0,0}=1$, and satisfy
\begin{equation}\label{eq:rank-two-coefficient-specialization}
 a_{n;e,l}(1)=\binom e l\binom{n-l}{e-l}.
\end{equation}
Indeed, setting $e=n-k$ in Lampe's formula changes its exponent
column to
\[
 \begin{pmatrix}-n+2l\\-n+2k\\n-l\\n-k\end{pmatrix}
 =m_n+\widetilde B_0\begin{pmatrix}e\\l\end{pmatrix}.
\]
Its two Gaussian binomials, in Lampe's source parameter, have
upper and lower indices $(e,l)$ and $(n-l,n-e)$.
Both are nonzero and nonnegative for the stated indices.
Passing from ordered products to based monomials, then making
the leading coefficient $1$, multiplies each coefficient by a
power of $q$. At $q=1$ the second Gaussian binomial becomes
$\binom{n-l}{n-e}=\binom{n-l}{e-l}$, proving
\eqref{eq:rank-two-coefficient-specialization}.

We compute the full degree of the actual module. Choose a basis
$s_0,s_1$ of $H^0(\mathcal O(\vec c))$ with $s_0(\xi)\ne0$,
and now take $\lambda_\xi=s_1(\xi)/s_0(\xi)$. The pencil
$(s_0,s_1)$ identifies the coarse projective line, and the sheaf
$\mathcal Q_\xi[n]$ has the presentation
\begin{equation}\label{eq:ordinary-squid-presentation}
 0\longrightarrow\mathcal O^n
 \xrightarrow{\ s_1I-s_0J_n(\lambda_\xi)\ }
 \mathcal O(\vec c)^n
 \longrightarrow\mathcal Q_\xi[n]\longrightarrow0.
\end{equation}
The determinant is $(s_1-\lambda_\xi s_0)^n$, a nonzero
section, so the map is injective. It is invertible away from
$\xi$. At this ordinary point put
$\zeta=s_1/s_0-\lambda_\xi$. Dividing the matrix by the unit $s_0$
gives $\zeta I-N$, with $Nv_i=v_{i+1}$ and $Nv_n=0$.
Its cokernel has generators $v_1,\ldots,v_n$ with relations
\[
 \zeta v_i=v_{i+1}\quad(1\leq i<n),\qquad \zeta v_n=0.
\]
Every generator equals $\zeta^{i-1}v_1$, and the remaining relation
is $\zeta^nv_1=0$. Conversely, mapping $v_i$ to $\zeta^{i-1}$ defines
the inverse identification with $\C[[\zeta]]/(\zeta^n)$ after completion.
The cokernel is thus the length-$n$ indecomposable at $\xi$,
which proves \eqref{eq:ordinary-squid-presentation}.

Applying $\Hom(T_{\mathrm{sq}},-)$ to its triangle is surjective
at the last nonshifted term, since
$\operatorname{Ext}^1(T_{\mathrm{sq}},\mathcal O)=0$.
Hence this is an $\operatorname{add}(T_{\mathrm{sq}})$-presentation
with stable index $n[\mathcal O(\vec c)]-n[\mathcal O]$, where
the brackets denote the standard summand classes in the split
Grothendieck group of $\operatorname{add}(T_{\mathrm{sq}})$.
By \eqref{eq:tame-actual-index}, deleting the original projective
coordinates from $g_Q^T$ gives this stable index. Its active
coordinates are therefore $(-n,n)^t$, and its exceptional
coordinates are zero. All remaining coordinates are the actual
projective coordinates recorded in $g_{n,\mathrm{fr}}$.

The exceptional summands and $\mathcal Q_\xi[n]$ lie in
different tubes, so the $R_{\mathrm{sq}}$-coordinates of
$\operatorname{Ext}^1(T_{\mathrm{sq}},\mathcal Q_\xi[n])$ vanish.
At the two line-bundle vertices, precomposition with $s_0,s_1$
gives $I,J_n(\lambda_\xi)$: multiplication by
$s_1/s_0=\lambda_\xi+\zeta$ on $\C[[\zeta]]/(\zeta^n)$ is that Jordan
block. The extra orbit-category Hom term is
$\operatorname{Ext}^1(T_{\mathrm{sq}},\tau^{-1}\mathcal Q_\xi[n])$
in the hereditary category; it vanishes by local freeness of
the line bundles and orthogonality of the torsion tubes.
Thus the sheaf Hom representation is the cluster-category
Hom representation. The identity
$\Sigma\mathcal Q_\xi[n]\simeq\mathcal Q_\xi[n]$
identifies the Hom and Ext representations in the cluster
category. Lemma~\ref{lem:tame-F} and
\eqref{eq:tame-actual-cc} give
\begin{equation}\label{eq:actual-character-full-degree}
 \delta_Q=x^{g_n}\cdot
 \sum_{0\leq l\leq e\leq n}
 \binom e l\binom{n-l}{e-l}(y'_1)^e(y'_2)^l,
 \qquad y'_i=x^{\widetilde B'e_i}.
\end{equation}

Define
\begin{equation}\label{eq:transferred-regular-element}
 c_n=x^{g_n}\cdot
 \sum_{0\leq l\leq e\leq n}
 a_{n;e,l}(q^\rho)(y'_1)^e(y'_2)^l.
\end{equation}
The active coordinates of $g_n$ and $m_n$ agree. With
$\lambda'(a,b)=a^t\Omega'b$, compatibility gives, for every
$e,h\in\Z^2$,
\begin{align*}
 \lambda'(g_n,\widetilde B'e)
 &=d\begin{pmatrix}-n\\n\end{pmatrix}^{\!t}e
 =\rho\,\lambda_0(m_n,\widetilde B_0e),\\
 \lambda'(\widetilde B'e,\widetilde B'h)
 &=d\,e^tB_K^t h
 =\rho\,\lambda_0(\widetilde B_0e,\widetilde B_0h),\\
 \lambda'(a,\widetilde B'e)&=0
 \quad\text{if $a$ is supported on frozen coordinates}.
\end{align*}
Thus the quantum factors in the normalized pointed products
agree after $q^{1/2}\mapsto q^{\rho/2}$; frozen shifts leave
these factors unchanged. Formula~\eqref{eq:transferred-regular-element}
is the element similar to $D_n$ with prescribed full degree
$g_n$, in the sense of \cite[Definition~4.4]{QinAnalogs}.
The transfer theorem
\cite[Lemma~4.17 and Proposition~4.18]{QinAnalogs} places $c_n$
in the common triangular basis of $\mathcal U_q(t')$.
If $\rho$ has a denominator, its proof extends the coefficient
ring for the parameter change and descends the triangular basis
to the original ring. Equations
\eqref{eq:rank-two-coefficient-specialization} and
\eqref{eq:actual-character-full-degree} give
$c_n|_{q^{1/2}=1}=\delta_Q$.

The frozen correction can also be read on exponent lattices.
Let $f'_1,\ldots,f'_m$ be the standard target basis, with active
coordinates first, and regard the columns $C_1,C_2$ of $C$ as
vectors in its frozen sublattice. Define the integral map $\ell$
from the source exponent lattice to the target exponent lattice by
\[
 \ell(f_1)=f'_1,\quad \ell(f_2)=f'_2,\quad
 \ell(f_{P_0})=-C_2,\quad\ell(f_{P_1})=C_1.
\]
Then
\[
 \ell\widetilde B_0=\widetilde B',\qquad
 \ell(m_n)=\begin{pmatrix}-n\\n\\-nC_2\end{pmatrix},\qquad
 g_n-\ell(m_n)=
 \begin{pmatrix}0\\0\\g_{n,\mathrm{fr}}+nC_2\end{pmatrix}.
\]
Thus the prescribed degree introduces exactly the frozen shift
$g_{n,\mathrm{fr}}+nC_2$. The compatibility calculation above
shows why this shift preserves the normalized $F$-coefficients
in the similar-element construction.

Every coefficient in \eqref{eq:transferred-regular-element} is
nonnegative and remains nonzero at $q=1$. The independent
columns of $\widetilde B'$ give distinct exponents for distinct
pairs $(e,l)$. Hence the Laurent support of $c_n$ is exactly
that of $\delta_Q$.

The character $\delta_Q$ is an element of $\C[N]$, hence of
the classical upper cluster algebra. Its $F$-support in $t$ is
disjoint from $J$. Lemma~2.13 of \cite{QinAnalogs} gives
nonnegative valuations at these newly frozen vertices, and
Lemma~\ref{lem:tame-original-frozen} gives the same inequalities
at the original frozen vertices. Equality of supports transfers
all these inequalities to $c_n$. Valuation invariance under
mutations at the two active vertices then places $c_n$ in
$\overline{\mathcal U}_q(t')$.

By uniqueness, the frozen common triangular basis containing
$c_n$ is $\mathfrak f_J\mathbf L$. Equation
\eqref{eq:tame-freezing-intersection} gives $c_n\in\mathbf L$.
Apply \cite[Theorem~9.5.1]{QinCanonical} to the ambient
unipotent algebra. The specialized localized basis contains
the original basis $\mathbf B^*$. Since the specialized element
$c_n|_{q=1}=\delta_Q$ lies in $\C[N]$, it has a finite expansion
in $\mathbf B^*$. Linear independence in the larger localized
basis forces that expansion to consist of this single basis
element. Thus $\delta_Q\in\mathbf B^*$.
\end{proof}

\subsection{Multiplication by an orthogonal rigid module}

\begin{lemma}\label{lem:tame-rigid-product}
If $\delta_M\in\mathbf B^*$ and $R$ is rigid with
$\operatorname{Ext}^1_\Lambda(R,M)=0$, then
$\delta_{R\oplus M}\in\mathbf B^*$.
\end{lemma}
\begin{proof}
Quantum dual canonical multiplication has nonnegative structure
coefficients in symmetric type, and normalized quantum cluster
monomials belong to this basis. These facts imply Laurent
positivity in every reachable seed as follows
\cite[Introduction]{KK19}. Expand a dual canonical element as a
finite Laurent polynomial, and multiply by a sufficiently large
cluster monomial from the chosen seed so that every exponent
becomes nonnegative. The resulting Laurent expansion is a
linear combination of distinct normalized cluster monomials,
all in the dual canonical basis. Its expansion in this basis
also has nonnegative coefficients, because it is a product of
two basis elements.
Linear independence identifies the two expansions and proves
nonnegativity of the Laurent coefficients, up to powers of $q$
introduced by normalization. For a localized basis element,
first clear its original frozen denominators. Nonnegative
Laurent coefficients are nonzero at $q=1$, so specialization
preserves their support.

Complete the distinct indecomposable summands of $R$ to a
reachable cluster-tilting module $T$, and let $t$ be its seed.
Let $J$ be the mutable vertices whose summands occur in $R$.
The $J$-coordinates of $E_T(M)$ vanish by Ext-orthogonality,
so the $F$-support in \eqref{eq:tame-actual-cc} is disjoint
from $J$. Let $\beta\in\mathbf L$ be the normalized quantum
dual canonical lift of $\delta_M$. Positivity shows that $\beta$
and $\delta_M$ have the same Laurent support. The leading
coefficient of $\beta$ specializes to $1$, and the common
support has the same unique leading degree in the order
$\preceq_t$. Since $\widetilde B$ has independent columns,
each Laurent exponent has a unique mutable exponent relative
to this degree. Thus the quantum $F$-support of $\beta$ is
also disjoint from $J$, and $\mathfrak f_J\beta=\beta$.

In $t'=\mathfrak f_Jt$, all variables occurring in the cluster
monomial for $R$ are frozen. Multiplication by this monomial,
normalized to have leading coefficient $1$, preserves the
frozen common triangular basis. Let $d$ be the resulting
basis element. Its specialization is
\[
 d|_{q^{1/2}=1}=\delta_R\delta_M=\delta_{R\oplus M},
\]
and its Laurent coefficients remain nonnegative. For a
summand $T_j$ of $R$, rigidity gives
$\operatorname{Ext}^1_\Lambda(T_j,R)=0$, while the hypothesis
gives $\operatorname{Ext}^1_\Lambda(T_j,M)=0$. Hence the
character of $R\oplus M$ has $F$-support disjoint from $J$.
Lemma~2.13 of \cite{QinAnalogs} gives nonnegative valuations
there, and Lemma~\ref{lem:tame-original-frozen} gives them at
the original frozen vertices. Equality of quantum and classical
supports transfers these inequalities to $d$. Mutation
invariance then gives $d\in\overline{\mathcal U}_q(t')$.

Equation~\eqref{eq:tame-freezing-intersection} puts $d$ in the
ambient common triangular basis. Its specialization is one
localized dual canonical basis element lying in $\C[N]$.
Expand it in the original basis $\mathbf B^*$; linear
independence of the localized basis makes this a single-term
expansion. Therefore $\delta_{R\oplus M}\in\mathbf B^*$.
\end{proof}

\section{Exhaustion of the basis in the two tame types}\label{sec:tame-exhaustion}

\begin{proof}[Proof of Theorem~\ref{thm:tame-realization}]
Fix a dimension vector $\mathbf d$. Write $\C[N]_{\mathbf d}$
for the corresponding homogeneous component in the original
dimension-vector grading, and
$\mathbf B^*_{\mathbf d}=\mathbf B^*\cap\C[N]_{\mathbf d}$.
If an irreducible component
$Z$ has rigid generic module $R$, complete $R$ to a reachable
cluster-tilting module. Its character is a cluster monomial,
which belongs to $\mathbf B^*$ by
\cite[Theorem~9.5.2]{QinCanonical}. Set
$n(Z)=0$ and $c_Z=\rho_Z=\delta_R$.

Otherwise use \eqref{eq:tame-generic-decomposition} and put
$n(Z)=n$. Choose $\xi$ in a dense open subset of the ordinary
parameter line on which the mouth character, injective envelope,
and dimension vector are constant. Such a common open subset
exists because these data are constructible in the one-parameter
family: for the character this follows by applying
constructibility to a finite basis of the relevant homogeneous
component of $U(\n)$; for the injective envelope it follows
from the socle multiplicities. Put
\[
 Q[r]=Q_{s,\xi}[r],\qquad b_s=\delta_{Q[1]},\qquad
 p_s=\delta_{I(Q[1])}.
\]
The generic evaluation is
\begin{equation}\label{eq:tame-generic-evaluation}
 \rho_Z=\delta_R b_s^n.
\end{equation}
Lemma~\ref{lem:full-coefficient-comparison} gives
$\delta_{Q[n]}\in\mathbf B^*$ at every slope. By
\eqref{eq:tame-orthogonality} and
Lemma~\ref{lem:tame-rigid-product},
\[
 c_Z=\delta_{R\oplus Q[n]}=\delta_R S_n(b_s,p_s)
 \in\mathbf B^*.
\]

For $0\leq k\leq\lfloor n/2\rfloor$, let $Z_k$ be the closure
of the family whose general module is
\begin{equation}\label{eq:tame-lower-component}
 R\oplus I(Q[1])^{\oplus k}
 \oplus Q_{s,\xi_1}[1]\oplus\cdots
 \oplus Q_{s,\xi_{n-2k}}[1],
\end{equation}
where the points $\xi_i$ are pairwise distinct and general in
the open subset just chosen. Every $Z_k$ is an irreducible
component by the direct-sum criterion in Section~\ref{sec:tame}:
the summands of $R$ are mutually Ext-orthogonal, its
nonprojective summands lie in exceptional tubes, the ordinary
mouths lie in distinct tubes, and projectives are
Ext-orthogonal to every module. By \eqref{eq:tame-dimension},
\[
 \underline{\dim}\bigl(R\oplus I(Q[1])^{\oplus k}
 \oplus Q_{s,\xi_1}[1]\oplus\cdots\oplus
 Q_{s,\xi_{n-2k}}[1]\bigr)
 =\underline{\dim}R+2k\underline{\dim}Q[1]
 +(n-2k)\underline{\dim}Q[1]
 =\mathbf d.
\]
Multiplicativity of generic evaluations gives
\[
 \rho_{Z_k}=\delta_R p_s^k b_s^{n-2k},\qquad Z_0=Z.
\]
Proposition~\ref{prop:tame-chebyshev} therefore yields
\begin{equation}\label{eq:tame-unitriangular}
 c_Z=\rho_Z+
 \sum_{k=1}^{\lfloor n/2\rfloor}
 (-1)^k\binom{n-k}{k}\rho_{Z_k}.
\end{equation}
For every displayed lower term the number of ordinary mouths
is $n(Z_k)=n-2k<n(Z)$.

The fixed-dimensional module variety has finitely many
irreducible components. Order them by increasing $n(Z)$,
choosing any order among equal values. Equation
\eqref{eq:tame-unitriangular}, together with the rigid case,
gives a finite unitriangular matrix from the dual semicanonical
basis $(\rho_Z)$ of $\C[N]_{\mathbf d}$ to $(c_Z)$. Its diagonal
entries are $1$, so the matrix is invertible and the $c_Z$ are
linearly independent and span $\C[N]_{\mathbf d}$. Each $c_Z$
is already a dual canonical element. Their number equals
$\dim\C[N]_{\mathbf d}$, hence they are exactly
$\mathbf B^*_{\mathbf d}$, with no repetitions. Taking all
dimension vectors proves the theorem.
\end{proof}

\end{document}